\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=22mm,bottom=22mm,headheight=16pt,headsep=16pt]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{microtype,amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[unicode]{hyperref}
\definecolor{ink}{HTML}{242424}
\definecolor{note}{HTML}{494949}
\definecolor{pale}{HTML}{D5D5D5}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Hypohamiltonian and hypotraceable graphs of logarithmic girth},pdfauthor={Mack Grenfell},pdfsubject={AI-generated research draft by OpenAI Codex, Claude Fable 5.2 and Claude Opus 5.5, not reviewed by a person. Vertex connectivity, spanning cycles and spanning paths},pdfkeywords={hypohamiltonian, hypotraceable, girth, bipartite graph}}

\newcommand{\need}[1]{\par\vskip 0pt plus #1\penalty-300\vskip 0pt plus -#1\relax}
\newcounter{partnumber}\newcommand{\parthead}[2]{\need{1.3\baselineskip}\addvspace{17pt plus 3pt}\refstepcounter{partnumber}\pdfbookmark[1]{#1. #2}{sec#1}{\Large\bfseries\color{ink}#1\quad #2\par}\nopagebreak\vspace{2pt}\nopagebreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1}\enspace}
\newcommand{\figtext}[1]{\par\vspace{5pt}{\small\color{note}\raggedright #1\par}}

\newcommand{\e}{\mathrm{e}}
\newcommand{\gr}{\operatorname{girth}}

\newcommand{\myend}{\unskip\nobreak\hfill\penalty50\hskip.9em\null\nobreak\hfill\(\square\)}
\newcommand{\sm}{\smallsetminus}

\newcommand{\Kmin}{10^4}
\newcommand{\ds}{d_*}
\newcommand{\pA}{\partial A}
\newcommand{\pB}{\partial B}
\newcommand{\out}{\operatorname{out}}
\newcommand{\inn}{\operatorname{in}}
\newcommand{\half}{\tfrac12}

\newtheoremstyle{plainblock}{5pt}{4pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{plainblock}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tableinput}{%
- & pu & 1 & \cdot & 2 & 1 & 1 & \cdot & 1 & 2 & \cdot & 1 & 1 & 2 & \cdot & 1 & 1 \\
- & pw & 1 & \cdot & 2 & 1 & 1 & \cdot & 2 & 1 & \cdot & 1 & 1 & 2 & \cdot & 1 & 1 \\
- & ru & 1 & 1 & 1 & 1 & 1 & \cdot & 1 & 2 & \cdot & 1 & 1 & 2 & \cdot & 1 & 2 \\
- & rw & 2 & \cdot & 1 & 1 & 1 & 1 & 1 & 1 & \cdot & \cdot & 2 & 2 & \cdot & 2 & 1 \\
- & qv & 1 & 1 & 2 & 1 & \cdot & 1 & 1 & 2 & \cdot & 1 & \cdot & 2 & \cdot & 1 & 2 \\
\midrule
a & pv & \cdot & 1 & 2 & 1 & 1 & 1 & 1 & 2 & \cdot & 1 & \cdot & 2 & \cdot & 1 & 2 \\
b & qw & 1 & 1 & 2 & 1 & \cdot & 1 & 1 & 1 & \cdot & 2 & \cdot & 2 & \cdot & 2 & 2 \\
c & pv & \cdot & 1 & 2 & 1 & 1 & \cdot & 2 & 2 & \cdot & 1 & \cdot & 1 & 1 & 2 & 2 \\
d & qw & 1 & 1 & 2 & 1 & \cdot & 1 & 1 & 1 & \cdot & \cdot & 2 & 2 & \cdot & 2 & 2 \\
e & pv & 1 & \cdot & 2 & 2 & \cdot & 1 & 1 & 1 & 1 & \cdot & 1 & 2 & \cdot & 2 & 2 \\
\midrule
1 & qw & 1 & 1 & 2 & 1 & \cdot & \cdot & 2 & 1 & \cdot & 2 & \cdot & 1 & 1 & 1 & 2 \\
2 & pv & 1 & \cdot & 2 & 1 & 1 & 1 & 1 & 2 & \cdot & \cdot & 1 & 1 & 1 & 1 & 1 \\
3 & qw & 2 & \cdot & 2 & \cdot & 1 & 1 & 1 & \cdot & 1 & 1 & 1 & 2 & \cdot & 1 & 2 \\
4 & rv & 2 & \cdot & 1 & 1 & 1 & 1 & 1 & 2 & \cdot & 1 & \cdot & 2 & \cdot & 1 & 1 \\
5 & qw & 1 & 1 & 2 & \cdot & 1 & \cdot & 2 & 1 & \cdot & 1 & 1 & 2 & \cdot & 1 & 1 \\
\midrule
p & qw & \cdot & \cdot & 2 & 1 & \cdot & 1 & 1 & 1 & \cdot & 1 & 1 & 1 & 1 & 2 & 1 \\
r & qw & 1 & 1 & \cdot & 1 & \cdot & 1 & 1 & 1 & \cdot & \cdot & 2 & 2 & \cdot & 2 & 2 \\
q & pv & 1 & \cdot & 2 & \cdot & \cdot & 1 & 1 & 1 & 1 & \cdot & 1 & 2 & \cdot & 2 & 2 \\
u & pv & \cdot & 1 & 2 & 1 & 1 & \cdot & \cdot & 2 & \cdot & 1 & \cdot & 1 & 1 & 2 & 2 \\
w & pv & \cdot & 1 & 2 & 1 & 1 & \cdot & 2 & \cdot & \cdot & 1 & \cdot & 1 & 1 & 2 & 2 \\
v & qw & 1 & 1 & 2 & 1 & \cdot & 1 & 1 & 1 & \cdot & \cdot & \cdot & 2 & \cdot & 2 & 2 \\
t & pv & \cdot & 1 & 2 & 1 & 1 & 1 & 1 & 2 & \cdot & 1 & \cdot & \cdot & \cdot & 1 & 2 \\
}

\begin{document}
\raggedbottom
\suppressfloats[t]
\thispagestyle{plain}
{\fontsize{23.4}{27}\selectfont\bfseries Hypohamiltonian and hypotraceable graphs\\of logarithmic girth\par}
\vspace{5pt}
Mack Grenfell\hfill{\small\color{note} 17 December 2026\par}
\smallskip

Can a hypohamiltonian graph have arbitrarily large girth? Such a graph has no spanning cycle but acquires one after the deletion of any vertex. In 2016 Zamfirescu recorded that even girth eight was unknown. We give such graphs of every sufficiently large order $n$ and every fixed vertex connectivity $k\ge3$, with girth of order $\log n$. For $k\ge\Kmin$ the girth is at least $\lfloor\log_{k-1}n\rfloor-3$ and every degree is $k$ or $k+1$. The same bounds hold for the analogous problem for spanning paths, including bipartite graphs of even order. Two explicit $4$-connected examples for spanning cycles have girth eight on $1682$ vertices and girth twelve on $16016$ vertices. Their verification is independent of the probabilistic argument.

A finite simple graph on at least three vertices is \emph{hypohamiltonian} if it has no spanning cycle but every one-vertex deletion has one. Replace cycle by path to define \emph{hypotraceable}. Write $\kappa,\delta,\Delta,\chi$ for vertex connectivity, minimum degree, maximum degree and chromatic number. Girth is the length of a shortest cycle, or $\infty$ for a forest. Logarithms are natural unless a base is shown.

\begin{theorem}\label{th:main}
Let $k\ge3$ be an integer and put $K=\max\{k,\Kmin\}$. For every integer $n\ge (K-1)^{22}$ there exist a hypohamiltonian graph and a hypotraceable graph on $n$ vertices satisfying
\[
  \kappa=\delta=k,\qquad \Delta\le K+1,\qquad
  \gr\ \ge\ \lfloor\log_{K-1}n\rfloor-3 .
\]
For even $n$ the hypotraceable graph may be chosen bipartite. If $k\ge\Kmin$, the only degrees are $k$ and $k+1$, with at most $10^4k^2$ vertices of degree $k+1$. For the hypohamiltonian graph $2000k$ suffice.
\end{theorem}

\lead{Comparison with the Moore bound.} In a graph of girth $g$ and minimum degree $k\ge3$, the paths of length $j=\lfloor(g-1)/2\rfloor$ starting at one vertex have distinct ends. There are at least $(k-1)^j$ such paths, so $g\le2\log_{k-1}n+2$. Thus for $k\ge\Kmin$ the lower bound in Theorem~\ref{th:main} has half the leading coefficient of this upper bound. The base $k-1$ is also the one in the classical girth lower bound of Erd\H os and Sachs for regular graphs \cite{ES}. Linial and Simkin \cite{LS} give a random greedy construction starting from a Hamilton cycle, with girth at least $c\log_{k-1}n$ for fixed $k$ and $0<c<1$ at large even orders. Here the host must forbid the spanning object while admitting it after every deletion.

For $3\le k<\Kmin$ the bound becomes $\lfloor\log_{9999}n\rfloor-3$. It holds from $n=9999^{22}$, just below $10^{88}$. In this range the construction has degree $10^4$ at all but a bounded number of vertices for each fixed $k$. The finite examples use quite different graphs.

In the other direction, the construction allows the girth to be prescribed exactly. For any fixed integers $k\ge3$ and $\gamma\ge3$ both classes occur at every sufficiently large order with $\kappa=\delta=k$ and girth $\gamma$. This follows from Theorem~\ref{th:host} below, which also controls induced subgraphs and the chromatic number. Table~1 lists what is proved and for which parameters.

\begin{figure}[!t]
\centering
\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{57mm}l>{\raggedright\arraybackslash}p{39mm}@{}}
\toprule
Result & Range & Girth at least & Further properties\\
\midrule
Theorem~\ref{th:main} & $k\ge3$, $K=\max\{k,\Kmin\}$, $n\ge(K-1)^{22}$ & $\lfloor\log_{K-1} n\rfloor-3$ & $\Delta\le K+1$\\
Theorem~\ref{th:host} & $K\ge\max\{k,\Kmin\}$, $\Delta(F)\le K/2$, $n\ge(f+1)(K-1)^{22}$ & $\min\{g,\gr(F)\}$ & induced $F$, $\chi$ from $F$\\
Corollary~\ref{cor:chi} & $k\ge\Kmin$, $n\ge(k-1)^{44}$ & $\lfloor\log_{k-1}\sqrt n\rfloor-3$ & $\chi\ge k/(5\log k)$\\
Proposition~\ref{prop:example} & $k=4$, $n=1682$ & $8$ & degrees $4$ and $5$\\
Theorem~\ref{app:th:main} & $k=4$, $n=16016$ & $12$ & degrees $4$ and $5$\\
Theorem~\ref{th:all} & $k\ge3$, $n\ge1218\max\{k,5\}+1373$ & $4$ & complete bipartite bags\\
\bottomrule
\end{tabular}
\endgroup
\figtext{\textbf{Table 1.} Summary. Every row has $\kappa=\delta=k$. Theorems~\ref{th:main}, \ref{th:host} and \ref{th:all} cover hypohamiltonian graphs, hypotraceable graphs and, for even $n$, bipartite hypotraceable graphs. In the bipartite case of Theorem~\ref{th:host}, $F$ must be bipartite. The threshold shown for Theorem~\ref{th:all} is the one for hypohamiltonian graphs. Corollary~\ref{cor:chi} covers the first two classes and the two finite examples are hypohamiltonian.}
\end{figure}

\lead{The girth question.} Hypohamiltonian graphs of girth $\gamma$ have been known for $3\le\gamma\le7$. M\'a\v{c}ajov\'a and \v{S}koviera constructed infinitely many cubic examples of girth seven, with cyclic connectivity six \cite{MS}. Goedgebeur and C.~T.\ Zamfirescu list the least order of a hypohamiltonian graph of girth $3,4,5,6,7$ as $18,18,10,25,28$, and for girths eight and nine give only the lower bounds $36$ and $61$ \cite[Table~1]{GZ}. Citing \cite{MS}, they note that no hypohamiltonian graph of girth greater than seven was known \cite[p.~237]{GZ}. C.~T.\ Zamfirescu's thesis of April 2016 states that it is unknown whether such graphs exist and repeats this observation in the discussion of a separate question about cubic graphs \cite[\S\S2.4 and~6.1]{Z16}. The remark recurs in December 2017 \cite[\S3]{GNZ}, where platypus graphs, a larger class, are found of every girth up to $16$, and in July 2019 \cite[\S2.2]{GZ19}. Theorem~\ref{th:host} gives hypohamiltonian graphs of every girth $\gamma\ge3$, which answers the question in the thesis, and Proposition~\ref{prop:example} shows that the least order at girth eight is at most $1682$.

These references document the question. We found no previous construction of hypohamiltonian or hypotraceable graphs of girth above seven in the sources checked through 17 December 2026. This is a limited literature comparison, particularly for very recent preprints. We make no claim of priority.

\lead{The connectivity question.} Thomassen asked in 1978 which integers occur as the connectivity or minimum degree of a hypohamiltonian graph, and C.~T.\ Zamfirescu asked in 2016 for $4$-connected hypotraceable graphs \cite[Questions~1 and~3]{J}, \cite[\S6.1]{Z16}. In a preprint submitted on 16 December 2026 Jooken answered both. For every $k\ge3$ he constructs a hypohamiltonian graph with $\kappa=\delta=k$ of every even order $n\ge102k+140$, and a hypotraceable one of every even order $n\ge3s_k(102k+140)$, where $s_k$ is the least odd integer at least $k/2$ \cite[Theorems~2 and~4]{J}. The constructions in those two theorems use even orders and contain complete bipartite subgraphs with $4$-cycles. His preprint of 17 November 2026 answers Gr\"otschel's question of 1978 on the existence of bipartite hypotraceable graphs, with examples of every even order $n\ge200$ having $20$ vertices of degree four and all others of degree three \cite[Theorem~7]{JB}.

\lead{What is taken from Jooken and what is added.} We use his five-part block, two-path obstruction, spanning path lemma, chain of ten blocks and construction with three graphs \cite[\S\S2--4, especially Lemmas~8, 9 and~11]{J}, and for the bipartite case the Petersen graph template of \cite[Theorem~6]{JB}. We include the obstruction proofs to specify which features survive the changes. The complete bipartite parts are replaced by sparse graphs of large girth, which requires the bag lemma of Section~2 and a table of routes through the block. Two chains are combined so that every chain value is $1$ or $-1$, and one reversed attachment per loop then gives a contradiction at a single central junction. A second loop at a centre of odd order gives odd $n$. Extra edges at intermediate junctions carry a prescribed induced subgraph and the edges that raise the connectivity of the two path constructions. At girth four the construction gives both odd orders in the two unrestricted classes and bipartite hypotraceable graphs of every sufficiently large even order, all with $\kappa=\delta=k$. Theorem~\ref{th:all} gives them with explicit bounds, by an elementary argument that uses none of the large constants.

\lead{Two finite examples.} Section~\ref{sec:example} gives a hypohamiltonian graph on $1682$ vertices with girth eight, $\kappa=\delta=4$ and $\Delta=5$. Its non-Hamiltonicity has a short proof. Its girth, its connectivity and a spanning cycle after each of the $1682$ deletions are checked by a program, independently of the probabilistic existence proof. Appendix~A replaces the generalised quadrangle in that example by a split Cayley hexagon and changes one junction. Theorem~\ref{app:th:main} gives a $4$-connected hypohamiltonian graph of girth twelve on $16016$ vertices, again with degrees four and five.

\parthead{1}{A stronger statement and the construction}
\begin{theorem}\label{th:host}
Let $k\ge3$ and $K\ge\max\{k,\Kmin\}$ be integers. Let $F$ be a simple graph on $f\ge0$ vertices with $\Delta(F)\le K/2$. Let $n\ge(f+1)(K-1)^{22}$ be an integer and put
\[
        g=\left\lfloor\log_{K-1}\bigl(n/(f+1)\bigr)\right\rfloor-3 .
\]
There exist a hypohamiltonian graph and a hypotraceable graph $G$, each of order $n$, with an induced copy of $F$ and
\[
 \kappa(G)=\delta(G)=k,\quad \Delta(G)\le K+1,\quad
 \gr(G)\ge\min\{g,\gr(F)\},\quad \chi(G)=\max\{3,\chi(F)\}.
\]
At most $10^4K(k+f+1)$ vertices have degree different from $K$. For the hypohamiltonian graph this bound improves to $2000K(f+1)$. Every cycle shorter than $g$ lies in the copy of $F$. For even $n$ and bipartite $F$ there is also a bipartite hypotraceable graph with the same properties except that $\chi(G)=2$.
\end{theorem}

The graph $F$ may be empty, with $f=0$, $\Delta(F)=\chi(F)=0$ and $\gr(F)=\infty$. Taking $K=\max\{k,\Kmin\}$ then gives Theorem~\ref{th:main}, with the sharper count of vertices of degree $k+1$ made in Section~9. Taking $F$ to be a cycle of length $\gamma\le g$ gives girth exactly $\gamma$. Induced universality alone was proved for hypohamiltonian graphs by C.~T.\ and T.~I.\ Zamfirescu \cite{ZZ}, answering a question of Chv\'atal from 1973, and for bipartite hypotraceable graphs by Jooken \cite[Theorem~7]{JB}. Here the host also has prescribed connectivity and bounded degree, and the short cycles of $F$ are its only short cycles.

The logarithm has base $K-1$ despite the vertices of degree $K+1$. In each bag there are few enough of these vertices to bound the number of vertices within distance $j$ by $2(K-1)^j$. Earlier in the proof, when we need to remove short cycles, the degree is only $\lfloor K/3\rfloor$. The gap between these two branching rates is what permits an additive loss in the girth bound.

\lead{How the proof works.} Let $X$ be a set of vertices inducing a bipartite subgraph, with classes labelled $+$ and $-$. Its \emph{surplus} is the number of positive vertices minus the number of negative ones. If every vertex of $X$ has degree two in a proposed spanning cycle, then the used edges leaving $X$, counted with the signs of their ends in $X$, sum to twice the surplus. Each used edge inside $X$ has one end of each sign and cancels. We use this identity at three scales.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\m in {0/{$D$},1.04/{$D$},3.14/{$D$},6.45/{$D$},7.49/{$D$},9.59/{$D$}}{
 \draw[fill=white,thick] (\x-.32,-.31) rectangle (\x+.32,.31);
 \node at (\x,0) {\m};
}
\foreach \x/\y in {-.97/-.32,.32/.72,1.36/1.65,2.55/2.82,3.46/4.30,5.29/6.13,6.77/7.17,7.81/8.1,9/9.27,9.91/10.56}
 \draw[very thick] (\x,0)--(\y,0);
\node at (2.1,.04) {$\cdots$};
\node at (8.55,.04) {$\cdots$};
\draw[thick] (4.795,0) circle (.49);
\node at (4.795,0) {$J$};
\node[above] at (-.66,.10) {$\xi$};
\node[above] at (3.86,.10) {$\xi$};
\node[above] at (5.75,.10) {$-\xi$};
\node[above] at (10.27,.10) {$-\xi$};
\foreach \x/\y in {-.3/3.44,6.15/9.89}{
 \draw[note] (\x,-.54)--(\x,-.62)--(\y,-.62)--(\y,-.54);
 \node[below,font=\footnotesize\sffamily] at ({(\x+\y)/2},-.67) {ten blocks};
}
\end{tikzpicture}
\figtext{\textbf{Figure 1.} An ordinary connection. The two chains transmit nonzero integral values, each at least $-1$. Balance at the middle junction $J$ forces $\xi=1$ or $\xi=-1$.}
\end{figure}

A \emph{bag} is a bipartite graph that supplies prescribed disjoint paths covering its vertices. Five bags form a balanced block $D$. Ten blocks in series rule out value zero by Jooken's obstruction. Joining two such chains as in Figure~1 reduces the possible values to two, with opposite signs at the two ends. After any deletion inside, some traversal has equal signs at the two ends. Sections~3--9 give the assembly, using only the bag lemma stated next. Sections~10--13 prove that lemma. Section~14 treats the chromatic number, Section~15 the example of girth eight and Section~16 all orders at girth four.

\parthead{2}{Bipartite graphs with prescribed spanning paths}
For a set of disjoint pairs of distinct vertices in a bipartite graph, a \emph{spanning linkage} consists of vertex-disjoint paths joining the prescribed pairs and covering the entire graph. Count the endpoints in the two classes with signs $+1,-1$. A necessary condition is
\begin{equation}\label{eq:balance}
       \text{signed sum of endpoints}=2\,\text{surplus}.
\end{equation}
Each path contributes twice its own surplus on the left. After a deletion we always compute the surplus on the surviving graph.

We call a bipartite graph with classes of sizes $m$ and $m+\sigma$, where $\sigma\in\{0,1,2\}$, a \emph{bag} if it has the following \emph{linkage property}. After at most one deletion, any one, two or three disjoint pairs of surviving vertices satisfying \eqref{eq:balance} have a spanning linkage. For spanning paths and cycles, Sections~3--8 require only this property and enough distinct attachment vertices. Section~16 observes that complete bipartite graphs are bags. For large girth we need sparse ones.

\begin{lemma}[Bag lemma]\label{lem:bag}
Let $K\ge\Kmin$ and $m\ge (K-1)^{20}$ be integers, let $\sigma\in\{0,1,2\}$ and put
\[
       g_0=\lfloor\log_{K-1}m\rfloor-1 .
\]
Prescribe a class for an optional vertex called the \emph{mark}, an integer $0\le\tau\le K/2$, and classes for at most $6K$ vertices called \emph{ports}. Then there is a bipartite graph with classes of sizes $m$ and $m+\sigma$ and girth at least $g_0$ with the following properties.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item It is a bag.
\item The mark, if prescribed, lies in its class and has degree $K-\tau$. The remaining vertices have degree $K$ except for at most $3K$ vertices of degree $K+1$.
\item The ports lie in their classes and have degree $K$. Ports and the mark are pairwise at distance at least $g_0$.
\item After the deletion of fewer than $K$ vertices, all surviving vertices other than a possibly isolated mark lie in one component.
\end{enumerate}
\end{lemma}

Either class may be the one called positive. The linkage property applies to arbitrary endpoints, not only to ports. We use the separation in part~3 only for the girth and colouring of the final graph. The mark may have reduced degree to allow for edges of $F$ at that vertex later. The proof builds an expanding sparse graph, adds edges that lengthen constrained paths and then fills the remaining degrees.

\lead{Conventions.} In the general construction different bags are disjoint. Every edge we add at a bag uses its own port. The only exceptions will be edges of the prescribed graph $F$, which use marks. Thus when the edge counts specify several edges of one type, the ends in a bag are always distinct. An edge denoted by two part names stands for an edge with one end in each part. We never place an edge at a port already used for another edge.

For example, a prescribed pair of positive endpoints after deleting a negative vertex from a balanced bag satisfies \eqref{eq:balance}. If two paths are required in an intact balanced bag, any pairing of two positive and two negative endpoints is allowed, including pairing the two positive endpoints together.

\parthead{3}{A sparse version of Jooken's block}
Let $k\ge3$ and $K\ge\max\{k,5\}$ be integers. Use five bags $Q_i=(A_i,B_i)$ with $|B_i|-|A_i|=\sigma_i$ and $(\sigma_1,\ldots,\sigma_5)=(1,1,2,2,1)$. In the names of edge types, and only there, abbreviate the parts $A_1,\ldots,A_5$ by $a,b,c,d,e$ and the parts $B_1,\ldots,B_5$ by $1,2,3,4,5$. Add seven \emph{special vertices} $p,r,q,u,w,v,t$. Give sign $+$ to $B_1,A_2,B_3,A_4,B_5$ and $p,r,v$, and sign $-$ to the others. Add a matching of size $k$ between $A_i$ and $A_{i+1}$ for each $i<5$. Write $K_1=\lfloor(K-1)/2\rfloor$ and $K_2=\lceil(K-1)/2\rceil$. The remaining exterior multiplicities in the block are
\[
\begin{array}{ccc|cc|cc|cc|cc|cc|cc}
pa&pe&r4&q5&q1&u1&u3&w3&wd&v2&v4&t1&tb&23&45\\\hline
K-2&1&k-1&K-2&1&1&K-2&K-2&1&K_1&K_2&K-1&1&2&2
\end{array}
\]
Thus $pa$ stands for $K-2$ edges from $p$ to distinct vertices of $A_1$, and $23$ for two disjoint edges between $B_2$ and $B_3$. The resulting block $D$ is balanced and bipartite, with $\sum_i|A_i|+7$ vertices of each sign (Figure~2). It is a spanning subgraph of the block of \cite[\S2]{J} after relabelling the two pairs of $B$-to-$B$ edges as in that construction and choosing the distinguished vertices of $A_5,B_1,A_4$ at $pe,q1,wd$ respectively, where $p,r,q,u,w,v$ play the roles of $\ell_1^+,\ell_2^+,\ell^-,r_1^-,r_2^-,r^+$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 many/.style={line width=1.15pt},one/.style={line width=.45pt},
 two/.style={line width=.45pt,double,double distance=1.3pt},
 mat/.style={line width=.8pt,densely dashed,note},
 sp/.style={circle,fill=ink,inner sep=1.5pt},
 lab/.style={font=\footnotesize,fill=white,inner sep=1pt}]
\foreach \i/\t/\b in {1/{B_1}/{A_1},2/{A_2}/{B_2},3/{B_3}/{A_3},4/{A_4}/{B_4},5/{B_5}/{A_5}}{
 \pgfmathsetmacro\x{2.3*(\i-1)}
 \draw[thick,fill=white] (\x-.5,-.55) rectangle (\x+.5,.55);
 \draw (\x-.5,0)--(\x+.5,0);
 \node at (\x,.27) {$\t$};
 \node at (\x,-.29) {$\b$};
}
\draw[mat] (.5,-.28)--(1.8,.27);
\draw[mat] (2.8,.27)--(4.1,-.28);
\draw[white,line width=4.4pt] (3.12,-.145)--(3.78,.135);
\draw[two] (2.8,-.28)--(4.1,.27);
\draw[mat] (5.1,-.28)--(6.4,.27);
\draw[mat] (7.4,.27)--(8.7,-.28);
\draw[white,line width=4.4pt] (7.72,-.145)--(8.38,.135);
\draw[two] (7.4,-.28)--(8.7,.27);
\node[sp,label={[label distance=-1pt]above:$t$}] (t) at (1.15,1.2) {};
\node[sp,label={[label distance=-1pt]above:$w$}] (w) at (5.75,1.2) {};
\node[sp,label={[label distance=-1pt]above:$u$}] (u) at (2.3,1.95) {};
\node[sp,label={[label distance=-1pt]above:$q$}] (q) at (4.6,2.7) {};
\node[sp,label={[label distance=-1pt]below:$v$}] (v) at (4.6,-1.2) {};
\node[sp,label={[label distance=-1pt]below:$r$}] (r) at (7.75,-1.2) {};
\node[sp,label={[label distance=-1pt]below:$p$}] (p) at (4.6,-2.05) {};
\draw[many] (t)--(.3,.55) node[lab,pos=.5] {$K{-}1$};
\draw[one] (t)--(2.0,.55);
\draw[many] (w)--(4.9,.55) node[lab,pos=.5] {$K{-}2$};
\draw[one] (w)--(6.6,.55);
\draw[one] (u) to[out=180,in=82] (-.15,.55);
\draw[many] (u) to[out=0,in=110] node[lab,pos=.45] {$K{-}2$} (4.45,.55);
\draw[one] (q) to[out=180,in=95] (-.38,.55);
\draw[many] (q) to[out=0,in=90] node[lab,pos=.5] {$K{-}2$} (9.2,.55);
\draw[many] (v)--(2.55,-.55) node[lab,pos=.5] {$K_1$};
\draw[many] (v)--(6.65,-.55) node[lab,pos=.5] {$K_2$};
\draw[many] (r)--(7.15,-.55) node[lab,pos=.55,xshift=13pt] {$k{-}1$};
\draw[many] (p) to[out=180,in=-90] node[lab,pos=.5] {$K{-}2$} (0,-.55);
\draw[one] (p) to[out=0,in=-90] (9.2,-.55);
\end{tikzpicture}
\figtext{\textbf{Figure 2.} The block $D$. Each rectangle is a bag, drawn with its positive part on top. Heavy lines carry the indicated numbers of edges, thin lines one edge, double lines two edges and grey dashed lines a matching of size $k$ between $A_i$ and $A_{i+1}$. The negative vertices $q,u,w,t$ are drawn above and the positive vertices $p,r,v$ below.}
\end{figure}

\begin{lemma}\label{lem:routes}
The block $D$ has a spanning path between any two vertices of opposite signs, one in $\{p,r,q\}$ and the other in $\{u,w,v\}$. For every vertex $z$ of $D$ there are a vertex of $\{p,r,q\}$ and a vertex of $\{u,w,v\}$, both of sign opposite to $z$, that are the ends of a spanning path of $D-z$.
\end{lemma}
\lead{Proof.} Jooken's proof of \cite[Lemma~9]{J} lists paths in a fixed small block and enlarges the parts. Our sparse block instead uses the counts in Table~2. Each entry records how many edges of that type to take, with a dot for zero. A part name stands for any vertex of that part. No edge between $A_i$ and $A_{i+1}$ is used. \begin{figure}[!t]
\centering
\begingroup\small\setlength{\tabcolsep}{4.5pt}\renewcommand{\arraystretch}{.99}
$\begin{array}{cc@{\hspace{12pt}}ccc@{\hspace{10pt}}cc@{\hspace{10pt}}cc@{\hspace{10pt}}cc@{\hspace{10pt}}cc@{\hspace{10pt}}cc@{\hspace{10pt}}cc}
\toprule
 z&\text{ends}&pa&pe&r4&q5&q1&u1&u3&w3&wd&v2&v4&t1&tb&23&45\\
\midrule
\tableinput
\bottomrule
\end{array}$
\endgroup
\figtext{\textbf{Table 2.} Routes through the block. Each row selects edges outside the bags for a spanning path of $D$ or of $D-z$. The first column gives the part of the deleted vertex $z$, or the vertex itself, with a dash for none. The second gives the two ends.}
\end{figure}
No entry exceeds the multiplicity of its type. When $z$ lies in a bag, the row also leaves at least one spare edge of every type touching the part of $z$, so it can avoid $z$ if $z$ is a port. Both statements hold for all $K\ge5$ and $3\le k\le K$, and the first fails for $K=4$, where $K_1=1$. Contract each bag. The selected multigraph on the surviving nodes is connected, with degree two at each surviving special vertex except the two ends, which have degree one. Each bag has degree $2$, $4$ or $6$, and the signs of the selected edge ends at the bag sum to twice its surviving surplus. For example the first row uses the connected chain of bags $Q_1,Q_5,Q_4,Q_2,Q_3$ via $q$, a $45$ edge, $v$ and a $23$ edge, with the remaining special vertices attached. The degree and balance tests are row counts.

Fix an Euler trail of the selected multigraph from one end to the other. Each passage of the trail through a bag arrives by one selected edge and leaves by another. Every exterior edge has its own port, so a bag of degree $2j$ receives $j\le3$ disjoint pairs of distinct ports, none equal to $z$. Their signed sum depends only on the set of ports, so \eqref{eq:balance} holds. Replace each passage by the corresponding path of a spanning linkage of the bag. The resulting path visits each surviving special vertex once and covers every bag, so it spans $D$ or $D-z$. \myend

The ends after a deletion cannot be prescribed. For $k=3$, deleting a neighbour of $r$ leaves $r$ with one neighbour in the block, so $r$ must then be an end.

\parthead{4}{Why two paths cannot cross freely}
Define the ends of $D$ by
\[
               L=\{p,r,q\}\cup A_4,\qquad R=\{u,w,v\}\cup A_5.
\]
Only $q$ in $L$ is negative and only $v$ in $R$ is positive. The next lemma is the obstruction of Jooken \cite[Lemma~8]{J}. It passes to $D$ because $D$ is a spanning subgraph of his block. We repeat the proof, since Sections~\ref{sec:example} and~16 apply it to blocks with other bags and multiplicities.

\begin{lemma}\label{lem:two}
Suppose two disjoint paths spanning $D$ each run from $L$ to $R$, with ends $q,x_L$ in $L$ and $v,x_R$ in $R$. Then
\[
                 x_R\ne u,\qquad x_R\in A_5\ \Longrightarrow\ x_L=p .
\]
\end{lemma}
\lead{Proof.} Count edges in the union of the two paths. Write $\pA_i$ for the number of these edges leaving $Q_i$ at $A_i$ plus the number of path ends in $A_i$. Define $\pB_i$ similarly. Counting the path edges inside $Q_i$ from its two sides gives $2|A_i|-\pA_i=2|B_i|-\pB_i$, that is
\begin{equation}\label{eq:local}
                         \pB_i=2\sigma_i+\pA_i .
\end{equation}
Call a path edge with exactly one end in a set an \emph{exit} of the set. Any nonempty set containing neither end in $R$ has an exit whose outer end is neither $q$ nor $x_L$. Indeed, follow a path from a vertex of the set towards its end in $R$. The analogous assertion holds with $L$ and $R$ interchanged. No path ends in any $B_i$.

Suppose first that the neighbour of $v$ on its path is outside $B_4$. The exterior edges at $B_4$ then lead to $B_5$ or to $r$, so $4\le\pB_4\le2+2$. Thus $\pA_4=0$ and $r$ has two path edges to $B_4$. Now $x_L$ is not in $A_4$ and is not $r$, which forces $x_L=p$. The set $Q_4\cup Q_5\cup\{r\}$ has exits only to $p$ and $q$. It must therefore contain $x_R$, so $x_R\in A_5$. Both assertions of the lemma hold in this case.

Now let $v$ use $B_4$. Then $v$ has no edge to $B_2$ and $2\le\pB_2\le2$, so $\pA_2=0$ and both edges at $t$ go to $B_1$. There must be an edge from $u$ to $B_3$. Otherwise $4\le\pB_3\le2+2$ gives $\pA_3=0$ and both edges at $w$ go to $B_3$. The set $Q_2\cup Q_3\cup\{w\}$ then has no exit and contains no end in $L$.

If $x_L=p$ and $x_R=u$, the edge at $u$ just found is its only edge. The set $Q_1\cup\{t\}$ could exit only to $p$ and $q$, a contradiction. It remains to treat $x_L\ne p$. Let $[ij]$ denote the number of path edges of the indicated type. From $\pA_2=0$, from \eqref{eq:local} at $Q_1$ and from the degrees two and one of $p$ and $q$,
\[
              [u1]=[pa]-[q1]=1+[q5]-[pe].
\]
Since $[45]\le2$, \eqref{eq:local} at $Q_5$ gives $[q5]\ge\pA_5\ge[pe]+\mathbf1_{x_R\in A_5}$. Since $u$ has path degree at most two and already uses an edge to $B_3$, we get $1\ge[u1]\ge1+\mathbf1_{x_R\in A_5}$. This excludes $x_R\in A_5$. It also gives $u$ a neighbour in $B_1$ as well as one in $B_3$, so $u$ is not an end. \myend

The proof uses only the list of edge types between the parts of the block, the bounds $[23],[45]\le2$ and the surpluses $\sigma_i$. It needs no other multiplicity bounds or internal edges beyond bipartiteness. The two conclusions play different roles. The first forces a negative edge between two $A_5$ parts. The second then prescribes both ends of a neighbouring positive edge, a pair that the construction omits.

\parthead{5}{Controlling the value of a connection}
A \emph{junction} is a bag. Between two junctions put a \emph{chain} of ten blocks $D_0,\ldots,D_9$. The first and last blocks meet the junctions at their $L$ ends. Successive blocks are joined at like ends, alternately $R,L,\ldots,R$. Each group of edges between consecutive members is a \emph{link}. These are the links of \cite[\S3]{J} with matchings in place of complete bipartite graphs.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Link & Three individual edges & Matching of size $k$\\
\midrule
$R$ to $R$ & $uw,wu,vv$ & $A_5$ to $A_5$\\
$L$ to $L$ & $pr,rp,qq$ & $A_4$ to $A_4$\\
$L$ to junction & $p,r$ to $+$ and $q$ to $-$ & $A_4$ to $+$\\
\bottomrule
\end{tabular}
\end{center}
Every edge of an ordinary link joins vertices of equal signs. A \emph{reversed} attachment interchanges $+$ and $-$ at the junction only. For a set $E$ of edges, the \emph{value} of a link at a block is the number of its edges in $E$ with a positive end in that block minus the number with a negative end there. The two values of a link between two blocks agree. If every vertex of a balanced block has degree two in $E$, the values of its two links sum to zero by the identity of Section~1. Hence, if every vertex of the ten blocks has degree two in $E$, the eleven links have values $\lambda,-\lambda,\ldots,\lambda$ at their blocks. We call $\lambda$ the value of the chain. The first link has only one edge with a negative end at $D_0$, so $\lambda\ge-1$.

\begin{lemma}[Jooken's chain obstruction]\label{lem:zero}
Suppose that the only edges leaving a block of the chain are those of its two links. Let $E$ be a set of edges such that every vertex of $D_0,\ldots,D_9$ lies on exactly two edges of $E$, and $E$ contains no cycle inside $D_0\cup\cdots\cup D_9$. Then the value $\lambda$ of the chain is nonzero.
\end{lemma}
\lead{Proof.} We follow \cite[Lemma~11]{J}. Suppose $\lambda=0$. An $R$-link has a single positive edge and every other link a single negative edge, so each link has no edge in $E$ or exactly two, one of each sign. Follow the edges of $E$ from a vertex of $D_4$ until leaving the chain, which is possible by acyclicity. It must reach the left end through $D_0,\ldots,D_3$ or the right end through $D_6,\ldots,D_9$. In each intervening block take the portion from its last entry on the starting side before its first departure on the far side. This gives a crossing even if the walk through the list of blocks backtracks. In each crossed block both links are used. Their four ends in the block are distinct, and $E$ induces two disjoint paths spanning the block between them. At least one passes from $L$ to $R$, so both do. In either group of four blocks the links between consecutive blocks have types $R,L,R$. Consider the negative edge of $E$ in one of these two $R$-links. If it were $uw$ or $wu$, the block containing its end $u$ would contradict the first assertion of Lemma~\ref{lem:two}. So it joins the two $A_5$ parts. By the second assertion, in all four blocks the positive edge of $E$ in the $L$-link ends at $p$. The middle $L$-link would therefore contain an edge $pp$, which it does not. \myend

\lead{Two chains.} The value \emph{presented} to a junction by a link is the same signed count taken at the ends in the junction. It equals the value at the block for an ordinary attachment and its negative for a reversed one. Put a balanced junction between two chains, with ordinary attachments there. This is a \emph{connection}. Let $E$ be a spanning cycle of a graph containing it, or a spanning path with neither endpoint in it. The middle junction is balanced and receives no other edges, so the two chain values sum to zero. Each is nonzero by Lemma~\ref{lem:zero}. Its first hypothesis holds in every graph built here, since all further edges are placed at junctions, and acyclicity holds since a chain is a proper part of the graph. Each is at least $-1$. So the chain values are $\xi$ and $-\xi$ with $\xi=\pm1$. With ordinary attachments at its two outer junctions the connection presents $(\xi,-\xi)$ to them. Reversing only the final attachment gives $(\xi,\xi)$.

\lead{Realisation.} We next traverse a connection by one spanning path that uses a single individual edge of each link. Call the common sign of the ends of that edge at the adjacent blocks the sign of the link. Throughout this traversal count signs at the block ends, before any reversal at an outer junction. The individual edges of a link offer both signs at each of its ends. By Lemma~\ref{lem:routes} an intact block can be crossed between any two individual link ends of opposite signs on different sides, and by the linkage property an intact balanced junction can be crossed between any two ports of opposite signs. An intact member thus reverses the sign. An intact connection has $21$ members and $22$ links, and it can be traversed with link signs $\xi,-\xi,\ldots,-\xi$ for either choice of $\xi$.

Now delete a vertex $z$ inside the connection. Cross the damaged member between two link ends of sign opposite to $z$. For a block these are supplied by the second part of Lemma~\ref{lem:routes}. For the middle junction, each of its two links has ports of both signs, those of sign opposite to $z$ survive, and two of them satisfy \eqref{eq:balance} in the damaged junction. Then propagate outwards. An intact block accepts every such pair of individual link ends of opposite signs, including an end forced by its neighbour. The damaged member keeps the sign and the twenty intact members reverse it, so the first and last links get equal signs. Which sign occurs depends on $z$. We claim only that this one traversal exists. Other spanning paths of a damaged connection, using more link edges, can have other values.

\parthead{6}{Closing a loop and changing the parity of the order}
At a central junction $J_0$ form one or two loops. A \emph{loop} is a sequence of connections separated by balanced \emph{intermediate junctions}, beginning and ending at $J_0$. It may consist of a single connection. Reverse only the final attachment of the last connection of each loop. Give $J_0$ surplus $0$ for one loop and $1$ for two.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.93cm,y=.93cm,font=\small]
\useasboundingbox (-3.1,-1.6) rectangle (11.1,1.0);
\foreach \x in {0,8}{
  \draw[thick] (\x,0) .. controls (\x-3.9,2.3) and (\x-3.9,-2.3) .. (\x,0);
  \node at (\x-1.97,0) {$\xi$};
  \node[fill=white,inner sep=1.5pt] at (\x-1.32,.66) {$\xi$};
  \node[fill=white,inner sep=1.5pt] at (\x-1.32,-.66) {$\xi$};
}
\draw[thick] (8,0) .. controls (11.9,2.3) and (11.9,-2.3) .. (8,0);
\node at (9.97,0) {$\zeta$};
\node[fill=white,inner sep=1.5pt] at (9.32,.66) {$\zeta$};
\node[fill=white,inner sep=1.5pt] at (9.32,-.66) {$\zeta$};
\foreach \x/\p in {0/0,8/{+1}}{
 \draw[thick,fill=white] (\x,0) circle (.45);
 \node at (\x,0) {$\p$};
}
\node at (-1.05,-1.34) {$2\xi=0$};
\node at (8,-1.34) {$2\xi+2\zeta=2$};
\end{tikzpicture}
\figtext{\textbf{Figure 3.} The central surplus is written inside each circle. A spanning cycle would solve the indicated equation with $\xi,\zeta\in\{-1,1\}$. After a deletion off centre the damaged loop has a traversal presenting opposite signs to the centre.}
\end{figure}

Consider a spanning cycle. At an intermediate junction the values presented by its two connections are $-\xi$ and $\xi'$, and they sum to zero. Thus all connections of a loop have the same $\xi$, and an intact loop presents two equal values to the centre. The values presented to $J_0$ sum to twice its surplus. Neither equation in Figure~3 has a solution. Denote the resulting non-Hamiltonian graph by $H$.

\lead{Deleting a vertex.} Suppose a vertex $z$ outside $J_0$ is deleted. Traverse every connection of the damaged loop as in Section~5, and cross each intact intermediate junction between ports of opposite signs. First record signs before reversing the final attachment. If $z$ lies in a connection, that connection has equal outer signs and every other one has opposite outer signs. If $z$ lies in an intermediate junction, cross that junction between two ports of sign opposite to $z$, one in each of its links. A loop of $a$ connections has $a-1$ intermediate junctions. Exactly one of these $2a-1$ traversals preserves the sign, so its two ends have equal signs before the reversal. Reversing the final attachment now gives one positive and one negative port at the centre. We call this a mixed traversal. Traverse any second loop with two positive ports at the centre. For deletions at $J_0$ itself use the following choices.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Deletion & One loop & Two loops\\
\midrule
Outside $J_0$ & mixed & mixed and $++$\\
Positive in $J_0$ & $--$ & $--$ and $++$\\
Negative in $J_0$ & $++$ & $++$ and $++$\\
\bottomrule
\end{tabular}
\end{center}

A traversal presenting two positive ports uses $p$ or $r$ at the ordinary attachment and $q$ at the reversed one, and a traversal presenting two negative ports uses $q$ and then $p$ or $r$. In the middle row with two loops give the $--$ choice to the loop containing the deleted port, if any. Thus even a port that is the only one of its sign in its link is never required after its deletion. In each row the sign sum equals twice the surviving surplus. For one loop join the two ports by one spanning path in $J_0$. For two loops pair each port of the first loop with a port of the second, using a spanning linkage. The cross-pairing gives a single spanning cycle. This proves that $H$ is hypohamiltonian.

Only $J_0$ can have odd order. The free choice between one and two loops therefore handles both parities. We next give two ways to use intermediate junctions without disturbing the obstruction.

\parthead{7}{Spanning paths and induced subgraphs}
\lead{Extra edges.} Allow further edges at balanced intermediate junctions of $H$, using spare ports or marks. They may go to other intermediate junctions or outside $H$. No new edge meets a block, a middle junction of a connection or the centre. Consider a spanning cycle of the enlarged graph, or a spanning path with neither endpoint in $H$. At any one such junction, let $\omega$ be the signed sum of its used extra incidences. Then
\[
                          -\xi+\xi'+\omega=0,\qquad \xi,\xi'\in\{-1,1\}.
\]
In particular $\omega$ is even. If at most one extra edge of each sign is available, then $\omega=0$ and $\xi'=\xi$. If there is just one extra edge in all, it goes unused.

\lead{Prescribing a subgraph.} On one loop insert $f$ distinct intermediate junctions, one per vertex of $F$. In each use a single marked vertex of either sign, with internal degree $K$ minus its degree in $F$. Join the marks exactly as in $F$. There are no other extra edges at these junctions. At every mark the number of used $F$-edges is even by the displayed identity, since all its incidences have the same sign. If any such edges are used, their non-isolated vertices all have positive even degree, so the edges contain a cycle. This cannot occur in a path or as a proper part of a spanning cycle. Thus no $F$-edge is used, and the argument of Section~6 applies unchanged. All the old deletion witnesses are still available. This proves the induced assertion for $H$.

\lead{From cycles to paths.} Take three disjoint graphs $H_0,H_1,H_2$ of Section~6. For odd order give one of them two loops, otherwise use one loop each. Put any prescribed copy of $F$ in $H_0$. In each graph reserve $k$ new intermediate junctions on one loop, distinct from those used for $F$. For each index $j$ these three junctions have spare ports $s_{ij}^+$ and $s_{ij}^-$, one of each sign. Add the edges
\[
                    s_{ij}^-s_{i+1,j}^+,\qquad i\in\mathbb Z/3,\quad 1\le j\le k .
\]
A spanning path would have both endpoints outside at least one $H_i$. The signed sums of the extra incidences vanish there by the preceding two paragraphs. The same contradiction at the centre as in Section~6 applies.

Delete a vertex $z$ in $H_i$. Use the spanning cycle of $H_i-z$ constructed in Section~6. Choose an untouched reserved junction in $H_i$ and keep all choices outside it. Inside, replace the original spanning path by two disjoint paths, each from an old terminal to one of the two spare ports. The endpoint sum is unchanged since the spare signs cancel. The linkage property gives these paths, so the cycle has become one spanning path of $H_i-z$ between the spare ports. Use the two new edges at these ports to enter the other graphs.

In a hypohamiltonian graph a spanning path can start at any prescribed vertex $x$. Take a cycle after deleting $x$, open it at any neighbour of $x$, and prepend $x$. Applying this at the two arrival ports finishes the spanning path after deletion. This construction adapts the three-graph argument of \cite[\S4]{J} to junctions whose ports must be separated.

\parthead{8}{The bipartite path construction}
Use a Petersen graph with spokes $i\,i'$ for $i\in\mathbb Z/5$ and oriented rim edges $i\to i+1$, $i'\to(i-2)'$, as in Figure~4. This is the template of \cite[Theorem~6]{JB}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\foreach \i in {0,...,4}{
 \coordinate (o\i) at ({90-72*\i}:1.85);
 \coordinate (i\i) at ({90-72*\i}:.85);
}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}
 \draw[->,line width=.5pt,shorten >=4pt,shorten <=4pt] (o\i)--(o\j);
\foreach \i/\j in {0/3,3/1,1/4,4/2,2/0}
 \draw[->,line width=.5pt,shorten >=4pt,shorten <=4pt] (i\i)--(i\j);
\foreach \i in {0,...,4}{
 \draw[line width=2.4pt,ink] (o\i)--(i\i);
 \fill[white,draw=ink,line width=.7pt] (o\i) circle (2.4pt);
 \fill[white,draw=ink,line width=.7pt] (i\i) circle (2.4pt);
 \node at ({90-72*\i}:2.17) {$\i$};
 \node[font=\footnotesize] at ({90-72*\i-21}:1.13) {$\i'$};
}
\begin{scope}[xshift=5.8cm,yshift=-.15cm]
\draw[thick] (0,.42) rectangle (.9,-.42);
\draw[thick] (3.0,.42) rectangle (3.9,-.42);
\node at (.45,0) {$i$};
\node at (3.45,0) {$i'$};
\draw[line width=2.4pt,ink] (.9,0)--(3.0,0);
\node[above] at (1.95,.05) {string $X_i$};
\draw[->,line width=.5pt] (0,.25)--(-.75,.62) node[left,font=\footnotesize,inner sep=2pt] {$\out(i)$ to $\inn(i{+}1)$};
\draw[<-,line width=.5pt] (0,-.25)--(-.75,-.62) node[left,font=\footnotesize,inner sep=2pt] {$\inn(i)$ from $\out(i{-}1)$};
\draw[->,line width=.5pt] (3.9,.25)--(4.65,.62) node[right,font=\footnotesize,inner sep=2pt] {$\out(i')$ to $\inn((i{-}2)')$};
\draw[<-,line width=.5pt] (3.9,-.25)--(4.65,-.62) node[right,font=\footnotesize,inner sep=2pt] {$\inn(i')$ from $\out((i{+}2)')$};
\end{scope}
\end{tikzpicture}
\figtext{\textbf{Figure 4.} The oriented Petersen template. Each heavy spoke is replaced by a string of connections. Each end junction $a$ has a positive port $\out(a)$ for its outgoing arrow and a negative port $\inn(a)$ for its incoming arrow.}
\end{figure}
Replace each spoke by a \emph{string} $X_i$ of ordinary connections from a balanced junction labelled $i$ to another labelled $i'$, with balanced intermediate junctions. Each end junction $a$ has one extra positive port $\out(a)$ and one extra negative port $\inn(a)$. For each rim arrow $a\to a'$ add the edge $\out(a)\,\inn(a')$.

An ordinary connection is bipartite, with its two end junctions using the same global sign convention. Indeed, each of its two chains has eleven equal-sign links, so reversing local colours at every link gives the same convention after both chains. Thus all the strings are balanced and the rim edges respect the global bipartition.

\lead{Raising connectivity.} Between each consecutive pair $X_i,X_{i+1}$ add $k$ independent edges joining ports of opposite global colours, using a different intermediate junction for every incidence. Add $F$ at further intermediate junctions of $X_0$ as in Section~7, respecting a bipartition of $F$. In a string containing neither endpoint of a putative spanning path, no new edge of either type can be used. The single extra incidence at a junction for connectivity is excluded by parity, and all marks lie on one string, so the even-degree argument of Section~7 applies there whenever that string contains neither endpoint. At each of its two end junctions the adjacent connection presents $1$ or $-1$. Exactly one rim edge must therefore be used there, and the two choices on the spoke have opposite signs.

At least three strings contain neither endpoint. On their associated Petersen vertices colour each vertex by whether its outgoing or incoming rim edge is used. Spokes join different colours. So does every rim arrow between these vertices. A used arrow joins an outgoing choice to an incoming choice, and an unused one joins an incoming choice to an outgoing choice. This is impossible, as the Petersen vertices of any three spokes span a five-cycle \cite[Observation~5]{JB}. Indeed, up to rotation the three indices include $\{0,1,2\}$ or $\{0,1,3\}$, giving the respective five-cycles
\[
          0,1,2,2',0',0 \qquad\text{and}\qquad
          0,1,1',3',0',0 .
\]

\lead{After a deletion.} Relabel cyclically so the damaged string is $X_0$. Every intact string has a spanning traversal between extra ports of opposite signs, in either order. The damaged one has a traversal between two ports of sign opposite to the global colour of the deleted vertex. For damage inside the string this is Section~5 and bipartite balance. At an end junction take both its extra port and its connection port opposite to the deletion. The signs at the far end then follow by propagation.

If the deleted vertex is positive, use the first of the following spoke orders, and otherwise the second. Consecutive spokes are joined by the rim edge between their adjacent ends. These are the two paths of \cite[Theorem~6]{JB}.
\[
\begin{array}{ccccc}
(3,3')&(1',1)&(2,2')&(0',0)&(4,4')\\
(2,2')&(4',4)&(3,3')&(0',0)&(1,1')
\end{array}
\]
Both arrows at the damaged spoke point inwards in the first row and outwards in the second. All other internal spokes use opposite signs. At each extremal spoke use the free opposite port as a path end. Concatenation gives the desired spanning path.

\parthead{9}{Order, degrees and girth of the assembly}
We now prove Theorem~\ref{th:host} from Lemma~\ref{lem:bag}. Let $k,K,F,f,n,g$ be as in the theorem.

\lead{Counting bags.} A connection has $20$ blocks and a middle junction, hence $101$ bags. The cycle construction has $f+1$ connections on its first loop, $f$ intermediate junctions, the centre, and one further connection when $n$ is odd. The three-graph construction has $k+f+1$ connections in $H_0$ and $k+1$ in each of $H_1,H_2$, again with one more when $n$ is odd. The bipartite construction has five strings, each with $2k$ intermediate junctions for the edges that raise the connectivity and two end junctions, and $f$ further junctions on $X_0$. The numbers $\nu$ of bags are therefore at most
\[
   102f+203,\qquad 306k+102f+407,\qquad 1020k+102f+515
\]
respectively. In every case $\nu\le1020(k+f+1)$, and $\nu\le203(f+1)$ for the cycle construction.

\lead{Sizes.} A block with parameters $m_1,\ldots,m_5$ has order $2\sum_im_i+14$. A junction with parameter $m$ has order $2m$, except that a centre of surplus one has order $2m+1$. The centre has surplus one exactly when $n$ is odd, and the bipartite construction is used for even $n$ only. So $n$ minus the fixed contributions is even. Distribute half of it among the $\nu$ parameters as equally as possible. There are fewer than $\nu/5$ blocks, so every parameter satisfies
\[
   m\ \ge\ \frac{n-3\nu-1}{2\nu}-1\ \ge\ \frac{n}{3\nu}
          \ \ge\ \frac{n}{(K-1)^2(f+1)} .
\]
Indeed $3\nu\le3060(k+f+1)\le6120K(f+1)\le(K-1)^2(f+1)$, and $n\ge18\nu$. In particular $m\ge(K-1)^{20}$. For a bag from Lemma~\ref{lem:bag} we obtain
\[
  g_0=\lfloor\log_{K-1}m\rfloor-1
      \ \ge\ \left\lfloor\log_{K-1}\bigl(n/(f+1)\bigr)\right\rfloor-3=g .
\]

\lead{Degrees.} At most $6K$ ports are needed in any bag. Indeed a bag of a block carries at most $4K+K_2+2$ exterior edges and a junction at most $4k+12$, the number at a centre with two loops. A port that carries an edge has total degree $K+1$, an unused port keeps degree $K$, and every mark has degree $K$. The vertices $p,r,q,u,w,v$ receive exactly one link edge each. Vertex $r$ has total degree $k$ and the other six special vertices, including $t$, have degree $K$. Consequently $\delta=k$ and $\Delta\le K+1$. The possible exceptions to degree $K$ are the vertices $r$, the used ports and the at most $3K$ vertices of degree $K+1$ in each bag from part~2 of Lemma~\ref{lem:bag}. There are at most $9K\nu+\nu/5$ of them. This is at most $10^4K(k+f+1)$, and at most $2000K(f+1)$ for the cycle construction.

For $K=k$ and empty $F$ the degrees are $k$ and $k+1$. The number of vertices of degree $k+1$ is at most $9k\nu$, which is at most $1827k$ in the cycle construction and at most $9k(1020k+515)\le10^4k^2$ in the other two. This completes the statement of Theorem~\ref{th:main}.

\lead{Connectivity.} Delete fewer than $k$ vertices. By part~4 of Lemma~\ref{lem:bag}, in each bag one component contains all surviving vertices except possibly its mark. Call it the large component of the bag. It contains all surviving ports. Each of the matchings of size $k$ retains an edge, joining the large components throughout each block, each chain and each loop or string. In the two path constructions the $k$ independent edges between graphs or strings join them all. A mark outside the large component of its bag has lost all its neighbours there, at least $K/2$ of them. These internal neighbourhoods are disjoint for different marks, so there can be at most one such mark. Since its total degree is $K$, one of its neighbours in $F$ survives, in the large component of another bag.

Vertex $t$ has $K$ neighbours in bags. Each other special vertex has at least $k-1$. If a surviving one has lost every bag neighbour, all $k-1$ deletions were in its block. Its individual link edge therefore leads to an intact junction port or to a surviving special vertex of another block, which has a bag neighbour. Thus the whole graph stays connected, and $\kappa\ge k$. The degree of $r$ gives equality.

\lead{Short cycles.} A cycle that uses an edge inside a bag and is not contained in the bag passes inside that bag between two distinct ports or marks. It has length at least $g_0\ge g$. A cycle inside one bag also has length at least $g$. The \emph{exterior graph} formed by all other edges is a forest off the marks. Indeed its bag vertices other than marks have degree at most one, and its edges between special vertices form a matching. The exterior edges at marks are the edges of $F$. Thus the only cycles shorter than $g$ are cycles of $F$, and $F$ is an induced subgraph because marks receive no other exterior edges.

\lead{Colouring.} Outside the bipartite version, colour each bag by colours $1,2$ and the special vertices properly along their matching with the same colours. At each monochromatic exterior edge other than an edge of $F$, recolour one bag port with colour $3$. Recoloured ports are pairwise nonadjacent, since ports of one bag are far apart and each port has a single exterior edge. Now overwrite the colours of the marks by a proper colouring of $F$ with colours $1,\ldots,\chi(F)$. If a mark has received the colour of its internal neighbours, recolour those neighbours with colour $3$. Such a mark has colour $1$ or $2$. The recoloured neighbours form an independent set at distance at least $g_0-1$ within their bag from its ports, they have no exterior edges, and their other neighbours keep the opposite bag colour. This gives $\chi\le\max\{3,\chi(F)\}$. Conversely, each unrestricted graph contains $F$ and a hypohamiltonian subgraph (the graph itself or one of the $H_i$). The latter is not bipartite, since deleting a vertex from either class would have to leave two classes of equal size. In the bipartite version the global bipartition gives $\chi=2$. This proves Theorem~\ref{th:host}, given Lemma~\ref{lem:bag}.

\parthead{10}{An expanding bipartite graph without short cycles}
Sections~10--13 prove Lemma~\ref{lem:bag}. Write
\[
 b=K-1,\qquad L=\log_b m,\qquad M=m+\sigma,\qquad \ds=\lfloor K/3\rfloor,
\]
\[
   \eta=1/50,\qquad h=\lceil M/8\rceil,\qquad
   \rho=\lfloor g_0/2\rfloor,\qquad \ell=\lceil 2\log K\rceil .
\]
We will use
\begin{equation}\label{eq:facts}
 L\ge20,\quad L-2\le g_0\le L-1,\quad
 b^{g_0}\le m/b,\quad \ds\le b/\e,\quad
 \ell+8+4\log K\le\eta\ds .
\end{equation}
Only the last inequality needs checking. Its left side is at most $6\log K+9$, below $K/150-1/50$ at $K=10^4$ and growing more slowly thereafter.

We first build a graph at degree $\ds$, where even a neighbourhood of radius $\rho$ is unlikely to contain many independent cycles. This leaves room to add edges for all the spanning paths, and then to meet the degree requirements. Only at that last stage do we need to count balls at almost the full degree $K$.

\lead{The random multigraph.} Let $\Gamma$ be the union of $\ds$ independent uniformly random perfect matchings between two sets of size $M$, as a multigraph. Every vertex has $\ds$ incidences, one in each matching. Write $e(S,S')$ for the number of edges of $\Gamma$ between $S$ and $S'$, counted with multiplicity. Let $\Gamma_x$ consist of all edges of $\Gamma$ with at least one end at distance less than $\rho$ from $x$, together with their endpoints. We claim that with positive probability the following hold, for all sets $S,S'$ in opposite classes and all vertices $x$.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[(E$_0$)] If $1\le |S|=s<h$ and $|S'|=4s$, then $e(S,S')<0.95\,\ds s$.
\item[(L$_0$)] If $|S|=|S'|=h$, then $e(S,S')>\eta\ds h$.
\item[(P$_0$)] The cycle rank of $\Gamma_x$ is less than $\ell$.
\end{enumerate}
Here a pair of parallel edges counts as a cycle of length two, and the cycle rank of a connected multigraph is its number of edges minus its number of vertices plus one.

\lead{Expansion of small sets.} Fix $1\le s<h$ and sets $S,S'$ of sizes $s,4s$. If (E$_0$) fails, some $\lceil0.95\,\ds s\rceil$ of the $\ds s$ incidences at $S$ lead into $S'$. In one matching the probability for $j$ specified incidences is at most $(4s/M)^j$ by sampling without replacement. The matchings are independent. There are at most $(20\e)^{0.05\ds s}$ choices of incidences, by choosing the omitted $\lfloor0.05\ds s\rfloor$ and using $\binom ar\le(\e a/r)^r$ with the right side increasing up to $r=a$. A union bound over the side of $S$, the sets and the incidences gives
\[
 2\binom{M}{s}\binom{M}{4s}(20\e)^{0.05\ds s}
   \Bigl(\frac{4s}{M}\Bigr)^{0.95\ds s}
 \ \le\ \Bigl(\frac Ms\Bigr)^{(6-0.2\ds)s}
 \ \le\ \Bigl(\frac sM\Bigr)^{4s}\ \le\ M^{-4}.
\]
Indeed $M/s>8$, $2\e^5/4^4<8$ and $(20\e)^{0.05}4^{0.95}<8^{0.75}$. The final step uses that $(s/M)^s$ decreases up to $M/\e$. Summing gives failure probability at most $M^{-3}$.

\lead{Edges between large sets.} Fix $S,S'$ of size $h$. If (L$_0$) fails for them, at least $\lceil(1-\eta)\ds h\rceil$ of the $\ds h$ incidences at $S$ avoid $S'$. Counting omitted incidences as above gives at most $(\e/\eta)^{\eta\ds h}$ choices. In one matching the partners of $j$ given vertices all avoid $S'$ with probability at most $(1-h/M)^j\le\exp(-j/8)$. The probability of failure for the fixed sets is therefore at most
\[
    (\e/\eta)^{\eta\ds h}\exp\bigl(-(1-\eta)\ds h/8\bigr)
    \ \le\ \exp(-0.02\,\ds h)\ \le\ \exp(-3M).
\]
Here $(1-\eta)/8-\eta\log(\e/\eta)>0.02$ and $\ds\ge3333$. Fixing the class of $S$ by symmetry gives at most $4^M$ pairs of sets, so (L$_0$) fails with probability at most $\e^{-M}$.

\lead{Few cycles near any vertex.} Fix a root $x$ and explore $\Gamma$ breadth first from $x$, exposing one matching entry at a time. For each vertex at distance less than $\rho$ from $x$, in order of discovery, and for each of the $\ds$ matchings, expose the partner of the vertex in that matching unless it is already known from the other side. Each exposure reveals one new edge, and the edges revealed are exactly those of $\Gamma_x$. There are at most $2\ds^{\rho-1}$ vertices at distance less than $\rho$, so at most $T=2\ds^{\rho}$ exposures. Given everything exposed so far, the partner is uniformly distributed over the vertices of the opposite class not yet matched in that matching, of which there are at least $M-T$. Call the exposure a \emph{hit} if the partner has been seen before. At most $T+1$ vertices have been seen, so each exposure is a hit with conditional probability at most $(T+1)/(M-T)$. The graph $\Gamma_x$ is connected, and each exposure adds one edge and adds a new vertex unless it is a hit. So the cycle rank of $\Gamma_x$ equals the number of hits. The gap between $\ds$ and $b$ is essential here. By \eqref{eq:facts},
\[
  \frac{4T^2}{m}\le\frac{16\ds^{g_0}}{m}
  \le\frac{16}{b}\,\e^{-g_0}\le\frac{16\e^2}{b}\,\e^{-L}\le\e^{-L}.
\]
In particular $T<M/2$. Pad the exploration to $T$ steps with non-hits. For any specified $\ell$ steps the probability that all are hits is at most $((T+1)/(M-T))^\ell$, by applying the conditional bound successively. Hence
\[
  \Pr\bigl[\text{at least $\ell$ hits}\bigr]\ \le\ \binom{T}{\ell}\Bigl(\frac{T+1}{M-T}\Bigr)^{\ell}
  \ \le\ \Bigl(\frac{4T^2}{m}\Bigr)^{\ell}\ \le\ \e^{-\ell L}\ \le\ m^{-2}.
\]
The last inequality uses $\ell\ge 2\log b$. Summing over the $2M\le3m$ roots, (P$_0$) fails with probability at most $3/m$. The three failure probabilities sum to less than one. Fix any outcome $\Gamma$ with all three properties.

\lead{Mild subgraphs.} Call a subgraph of $\Gamma$ \emph{mild} if each of its vertices keeps all but at most $\eta\ds$ of its incidences in $\Gamma$. Vertices may be removed freely. Only the losses at surviving vertices count, whether an edge or its other end was removed. Every mild subgraph has the following two properties, and keeps them when edges are added between its vertices.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[(E)] Every set of $s<h$ vertices in one class has at least $4s$ distinct neighbours.
\item[(L)] Every two sets of size $h$ in opposite classes have an edge between them.
\end{enumerate}
Indeed, a set $S$ violating (E) would send its at least $(1-\eta)\ds s$ surviving incidences into a set of $4s$ vertices of the original opposite class, extending the neighbourhood there if necessary, contrary to (E$_0$). Two sets violating (L) would have lost all of their more than $\eta\ds h$ common edges at the $h$ vertices of one of them.

\lead{Pruning cycles.} As long as the current multigraph has a cycle shorter than $g_0$, delete one of its edges. The result is a simple graph of girth at least $g_0$. We claim that every vertex $x$ loses fewer than $\ell$ incidences. Let $e_1,\ldots,e_j$ be the edges deleted at $x$, in this order. When $e_i$ is deleted it lies on a cycle shorter than $g_0$ of the current graph. This cycle passes through $x$ and avoids $e_1,\ldots,e_{i-1}$. Each of its edges has an end at distance at most $\lfloor(g_0-2)/2\rfloor<\rho$ from $x$, so it is a cycle of $\Gamma_x-\{e_1,\ldots,e_{i-1}\}$. Hence $e_i$ is not a bridge of that graph, and deleting it lowers the cycle rank by one. Therefore $j$ is at most the cycle rank of $\Gamma_x$, which is less than $\ell$ by (P$_0$).

Now remove $\sigma$ vertices from one class. The resulting \emph{base graph} is simple, has classes of sizes $m$ and $m+\sigma$ and has girth at least $g_0$. Each of its vertices has lost at most $\ell-1$ incidences of $\Gamma$ to the pruning and at most $\sigma\le2$ to the removed vertices. By \eqref{eq:facts} the base graph is mild.

The argument bounds deleted edges at a vertex by a cycle rank. It permits nearby short cycles to intersect, even when they share many edges.

\parthead{11}{Extending a path with a prescribed segment}
A \emph{demand} is an input to the linkage property. It consists of at most one deleted vertex $z$ and one, two or three disjoint pairs of other vertices satisfying \eqref{eq:balance} after the deletion. For each demand order the pairs arbitrarily, once and for all, and remove $z$ if present. Route all pairs but the last in turn. Join each by a shortest path in the base graph from which $z$, the earlier paths and the terminals of all later pairs have been removed.

\lead{Short paths exist.} In a mild graph any two vertices $x,x'$ are joined by a path of length at most $\tfrac32\log M$. Let $S_i$ be the set of vertices reachable from $x$ by a walk of length $i$. They lie in one class, and (E) gives $|S_{i+1}|\ge4|S_i|$ while $|S_i|<h$. Thus some $S_i$ with $i\le\lceil\log_4 h\rceil$ has size at least $h$. Do the same from $x'$. If the two large sets lie in opposite classes, (L) gives an edge between them. Otherwise replace one set by the neighbourhood of $h-1$ of its vertices, which has size at least $4(h-1)\ge h$. The distance is at most $2\lceil\log_4 h\rceil+2\le2\log_4 M+2\le\tfrac32\log M$, using $4h\le M$ and $\log M>180$.

\lead{Mildness persists.} Let $P$ be any path of length at most $\tfrac32\log M$ in the base graph and $x$ a vertex off $P$. Two neighbours of $x$ at distance $j$ along $P$ close a cycle of length $j+2\ge g_0$. Thus $x$ has at most
\[
  1+\frac{3\log M}{2(g_0-2)}
     \ \le\ 1+\frac{1.5\cdot1.01L\log b}{L-4}
     \ \le\ 1+2\log K
\]
neighbours on $P$, since $M\le m+2$ and $L\ge20$. This also applies to a terminal forbidden while $P$ was chosen. At any surviving vertex we lose at most $\ell+1$ incidences in forming the base graph, one more to $z$, at most four to later terminals and at most $2(1+2\log K)$ to earlier paths. These add to at most $\eta\ds$ by \eqref{eq:facts}. Inductively each routing graph is mild, so the short paths exist. Fix these choices using only the base graph. The \emph{residual graph} $R$, obtained by removing $z$ if present and the chosen paths but retaining the last pair $y,y'$, is mild. Each class of $R$ has size at least $m-3\log M-3\ge0.99M$.

\lead{The last pair.} Each routed path has endpoint sum equal to twice its own surplus, so \eqref{eq:balance} holds for $y,y'$ in $R$. For this demand call the edges of the current bag \emph{ordinary}, restricting them to the vertices of $R$ in the path argument. If $y,y'$ lie in opposite classes, then $R$ is balanced. Add a virtual edge $yy'$, parallel to the ordinary edge $yy'$ if there is one, and call it the \emph{designated segment}. Otherwise $y,y'$ lie in a class with one vertex more than the other. Add a dummy vertex $y_0$ to the other class, adjacent to $y$ and $y'$ only, and let the designated segment be the path $y\,y_0\,y'$. In both cases the augmented graph $R^+$ is balanced, and deleting the designated segment (including the dummy when present) from a spanning cycle through it gives the desired path from $y$ to $y'$. Call the demand solved when there is such a cycle with ordinary edges on $R$ and the designated segment. The edges added to the bag in Section~12 are ordinary and never involve $y_0$.

Call a path in $R^+$ \emph{admissible} if it contains the designated segment, has its ends in opposite classes and leaves a set of vertices that has a perfect matching of ordinary edges. Such a path exists. Use just the virtual edge, or extend $y\,y_0\,y'$ at $y'$ by one ordinary edge. The remaining vertices form a balanced graph obtained from $R$ by removing two or three vertices, and it satisfies Hall's condition. For a set of $1\le s<h$ vertices on either side this follows from (E), as $4s-3\ge s$. A larger set $S$ with fewer neighbours than vertices would have a set $S'$ of non-neighbours on the opposite side that is larger than the complement of $S$ on its own side. By (L) we have $|S'|<h$. All neighbours of $S'$ lie in that complement, so $S'$ is a nonempty set of fewer than $h$ vertices with fewer neighbours than vertices. This contradicts the case already treated.

\lead{Rotations.} At any stage take an admissible path $P=x_0x_1\cdots x_j$ of maximum order in the graph consisting of $R^+$ and the ordinary edges added so far between vertices of $R$. Neither end has an ordinary neighbour off $P$. Otherwise append that neighbour and its mate in a perfect matching of the complement, which gives a longer admissible path. Keep $x_0$ fixed and call the other end the \emph{moving end}. If the moving end $x_j$ has an ordinary neighbour $x_i$ on the path with $i<j-1$ and the edge $x_ix_{i+1}$ is not in the designated segment, then
\[
       x_0\cdots x_i\,x_j\,x_{j-1}\cdots x_{i+1}
\]
is again an admissible path on the same vertices. Its moving end $x_{i+1}$ lies in the class of $x_j$. We call this a \emph{rotation} at $x_i$ (Figure~5). Let $U$ be the set of all moving ends obtainable from $P$ by sequences of rotations. All of them lie in one class, none is the dummy (which lies inside the designated segment), and by maximality every ordinary neighbour of $U$ lies on $P$. Write $N(U)$ for the set of these neighbours.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 vx/.style={circle,fill=ink,inner sep=1.5pt},ov/.style={circle,draw=ink,fill=white,line width=.7pt,inner sep=1.7pt}]
\foreach \i in {0,...,11} \coordinate (c\i) at (\i*1.02,0);
\draw[line width=.6pt] (c0)--(c1) (c3)--(c6) (c7)--(c11);
\draw[line width=2.4pt] (c1)--(c3);
\draw[line width=.6pt,densely dashed] (c6)--(c7);
\draw[line width=.6pt] (c11) to[out=142,in=38] (c6);
\foreach \i in {0,...,11} \node[vx] at (c\i) {};
\node[ov] at (c7) {};
\node[below=3pt] at (c0) {$x_0$};
\node[below=3pt] at (c6) {$x_i$};
\node[below=3pt] at (c7) {$x_{i+1}$};
\node[below=3pt] at (c11) {$x_j$};
\node[below=3pt,font=\footnotesize\sffamily] at (2.04,-.02) {designated segment};
\end{tikzpicture}
\figtext{\textbf{Figure 5.} A rotation at $x_i$. The dashed edge $x_ix_{i+1}$ is replaced by the edge $x_ix_j$, and the circled vertex $x_{i+1}$ becomes the moving end. The heavy designated segment is never broken.}
\end{figure}

\lead{The rotation bound.} Let $U^-$ and $U^+$ be the sets of predecessors and successors of the vertices of $U$ on the original path $P$. The argument of P\'osa \cite{P} gives
\[
       N(U)\subseteq U^-\cup U^+\cup\{x_0,y,y'\},\qquad\text{so}\qquad |N(U)|\le2|U|+3 .
\]
To prove this let $x_i\in N(U)$ with $x_i\notin\{x_0,y,y'\}$ and suppose that neither $x_{i-1}$ nor $x_{i+1}$ lies in $U$. A rotation removes one edge of the current path, joining the pivot to the new moving end. Consider the first rotation in any sequence that removes $x_{i-1}x_i$ or $x_ix_{i+1}$. Its new end is $x_i$ or one of $x_{i-1},x_{i+1}$. The first is excluded since $x_i$ is not in the class of $U$, and the second by assumption. So every path obtained by rotations contains both edges. Now take such a path whose moving end $x'$ is adjacent to $x_i$. If $x'$ is a neighbour of $x_i$ on the path, then $x'\in\{x_{i-1},x_{i+1}\}$. Otherwise rotate at $x_i$. This is allowed, since $x_i$ is none of $y,y',y_0$ and so neither path edge at $x_i$ belongs to the designated segment. The new end is $x_{i-1}$ or $x_{i+1}$. Both cases contradict the assumption.

The ordinary graph on the vertices of $R$ contains $R$, so it has (E), (L) and minimum degree at least $(1-\eta)\ds$. In particular $|U|=1$ is impossible, as it would give at most five neighbours. For $2\le |U|<h$ we would have $4|U|\le2|U|+3$, again impossible. Thus $|U|\ge h$. Now (L) puts all but at most $h-1$ vertices of the opposite class in $N(U)$. This second use of expansion yields
\[
  2|U|+3\ \ge\ |N(U)|\ \ge\ 0.99M-h+1,\qquad
  |U|\ \ge\ 2M/5 .
\]

\parthead{12}{One set of added edges for all demands}
\lead{Closing pairs.} For each $x'\in U$ take a rotated path with moving end $x'$, keep $x'$ fixed and rotate the other end. By the same bound, with $x'$ in place of $x_0$, this gives at least $2M/5$ ends in the other class. For each of them, $x''$ say, some admissible path of maximum order has ends $x'$ and $x''$. Call $(x',x'')$ a \emph{closing pair} of the demand. All first coordinates are in one class of $R$, all second coordinates in the other. Thus there are at least $4M^2/25$ distinct unordered closing pairs, even if the second set of ends depends on the first end.

Suppose a closing pair $(x',x'')$ is an ordinary edge. Its path has more than two vertices by the bound on $U$, so the closing edge is outside that path. Together they form a cycle $C$ through the designated segment. If $C$ spans $R^+$, the demand is solved. Otherwise some ordinary edge joins a vertex $x$ of $C$ to a vertex $\bar x$ off $C$, because any two vertices of the mild graph $R$ are joined by a path. Here $x\ne y_0$, and at least one of the two cycle edges at $x$ is outside the designated segment. Remove that edge, append $\bar x$ at $x$ and then the mate of $\bar x$ in a perfect matching of the vertices off $C$. The ends are again opposite and the unused matching edges cover the new complement. This is an admissible path with two more vertices. Hence, as long as the demand is unsolved, no closing pair is an ordinary edge, and adding any closing pair as an ordinary edge either solves the demand or increases the maximum order of an admissible path. Adding further ordinary edges never undoes a solution and never lowers that maximum. An admissible path has even order between $2$ and $2M$, since even with the dummy neither class exceeds $M$. So a demand is solved after at most $M$ such \emph{advances}.

\lead{Proposals.} Independently of the base graph, propose $64M$ independent uniformly random pairs across the two original classes of size $M$. Starting from the base graph, reject a proposal if either vertex was removed in forming that graph, if either vertex has already received $1600$ new edges, or if the two vertices are at distance less than $g_0-1$ in the current bag. Otherwise add the edge. The girth stays at least $g_0$ and the maximum degree stays at most $\ds+1600<K/2$. This rule makes no reference to demands.

Condition on the base graph and any history before a proposal. For a fixed unsolved demand choose a maximum admissible path and its closing pairs from this history alone. None of these pairs contains a removed vertex, since they lie in $R$. There are at most $128M/1600$ vertices at the cap, excluding at most $0.08M^2$ pairs. A ball of radius $g_0-2$ has fewer than $2b^{g_0-2}$ vertices, by the current degree bound. Thus fewer than $2Mm/b^3$ pairs are too close, counting from one class in the entire current bag, including vertices outside $R$. The conditional probability of an accepted closing pair is at least
\[
  \frac4{25}-0.08-\frac2{b^3}\ \ge\ \frac1{16}.
\]

\lead{Simultaneous success.} For this demand count a success at an accepted closing pair, or on every proposal after the demand is solved. Let $X_i$ be its indicator on proposal $i$ and put $S_j=\sum_{i=1}^j X_i$. Given any history through proposal $i-1$, the conditional mean of $4^{-X_i}$ is at most $1-(3/4)(1/16)=1-3/64$. Multiplying by $4^{-S_{i-1}}$ and taking expectations gives, by induction,
\[
 \Pr(S_{64M}<M)\le 4^M\,\mathbb E[4^{-S_{64M}}]
 \le 4^M(1-3/64)^{64M}\le \e^{-(3-\log 4)M}<\e^{-9M/8}.
\]
Here the first step is Markov's inequality. An unsolved demand has fewer than $M$ successes.

Encode a demand by one deletion slot and six terminal slots, padding unused slots with a blank. There are at most $(2M+1)^7<\e^{M/8}$ demands. A union bound shows that the probability of any failure is below $\e^{-M}$. This includes every choice of endpoints made after seeing the completed graph. On success, deleting the designated segment from each spanning cycle gives the last path, completing the prescribed linkage. No virtual edge or dummy vertex is inserted into the bag. The following degree completion preserves all the ordinary edges so far.

\parthead{13}{Filling degrees and keeping the bag connected}
\lead{Completion.} Choose the mark, if one is prescribed, and set all target degrees to $K$ except for its target $K-\tau$. The target sums of the two classes differ by at most $2K+\tau\le3K$. Increase that many targets by one, at distinct unmarked vertices of the class with the smaller sum. Now the sums agree, and every target exceeds the present degree of its vertex, which is below $K/2$. Call a vertex \emph{deficient} while its degree is below its target.

\lead{Balls during completion.} At most $3K$ vertices have degree above $K$, and each contributes only one extra incidence. From any root write $a_i$ for the size of layer $i$ and $t_i$ for its number of vertices of degree $K+1$. Then $a_1\le K+1$ and $a_{i+1}\le b a_i+t_i$ for $i\ge1$, because every vertex in layer $i$ has a neighbour in the preceding layer. As $\sum t_i\le3K$,
\[
 a_j\ \le\ (K+1+3K/b)b^{j-1}\ \le\ (K+5)b^{j-1}
 \qquad (j\ge1).
\]
Thus a ball of radius $j$ has fewer than $2b^j$ vertices, including its centre.

\lead{Filling the deficits.} Use the switching idea of Erd\H os and Sachs \cite{ES}, protecting all previously required edges. While possible, join deficient vertices in opposite classes at distance at least $g_0-1$. This keeps the girth. If deficiencies remain when this stops, they have equal positive sums in the two classes. All deficient vertices in one class lie within distance $g_0-2$ of any deficient vertex of the other. Thus total deficiency is less than $4(K+1)b^{g_0-2}\le4(K+1)m/b^3<m$. On the side of size $m$ the target sum was at least $Km-K/2$, and the degree sum before this stage was below $Km/2$. Hence more than $Km/2-K/2-m>Km/3$ edges have been added in this stage. Call them \emph{completion edges}.

Take deficient vertices $x,x'$ in opposite classes. Choose a completion edge $\bar x\bar x'$, with $\bar x$ in the class of $x$, both of whose ends are at distance at least $g_0$ from both $x$ and $x'$. One exists, since fewer than $4b^{g_0-1}$ vertices lie within distance $g_0-1$ of $x$ or $x'$ and they meet fewer than $4(K+1)b^{g_0-1}\le4(K+1)m/b^2<Km/3$ edges. Replace $\bar x\bar x'$ by the two edges $x\bar x'$ and $\bar xx'$. A cycle shorter than $g_0$ through exactly one new edge would contradict the distance condition. A cycle through both would contain a path between $\bar x'$ and $x'$ or between $x$ and $\bar x$, of length at least $g_0$ in the old graph, or a path from $\bar x$ to $\bar x'$ avoiding the removed edge, of length at least $g_0-1$ by the old girth. So the girth is kept. The switch lowers the total deficiency by two, keeps all other degrees and increases the number of completion edges. Count both new edges as completion edges. The same choice remains possible at each switch, so repeat until no vertex is deficient. No edge of the base graph or of Section~12 is ever removed. Now every vertex has its target degree, which proves part~2.

\lead{Ports.} Choose the ports one at a time in the prescribed classes. Avoid the mark, the at most $3K$ vertices with increased targets and all vertices within distance $g_0-1$ of the mark or of an earlier port. At each step fewer than $(6K+1)\cdot2b^{g_0-1}+3K+1\le(12K+2)m/b^2+3K+1<m$ vertices are excluded, so a choice exists in either class. This proves part~3.

\lead{Connectivity after deletion.} Delete fewer than $K$ vertices. By (L) for the base graph any two sets of $h$ surviving vertices in opposite classes are still joined by an edge. A component containing at least $h$ vertices in one class contains all but fewer than $h$ survivors in the other, hence at least $h$ there too, since $m-K>2h$. Thus at most one component is large in this sense.

Consider any component with both class sizes below $h$, say $s'\le s<h$. By (E) for the base graph, $4s\le s'+K-1$, so $s<K/3$. Two distinct vertices have at most one common neighbour since $g_0>4$, and their degree sum before deletion is at least $3K/2$ since only one mark is allowed. If $s\ge2$, two vertices on that side have lost at least $3K/2-1-s'>K-1$ distinct neighbours, impossible. If $s=s'=1$ the adjacent vertices have disjoint neighbourhoods by bipartiteness and have lost at least $3K/2-2>K-1$ distinct neighbours. Thus any small component is an isolated vertex of original degree below $K$, necessarily the mark. Since many unmarked vertices survive, a large component exists and contains all of them. This proves part~4, completing Lemma~\ref{lem:bag} and Theorems~\ref{th:main} and~\ref{th:host}. \myend

The proof gives a randomised construction for one bag. Sample the matchings, prune cycles, propose pairs, complete degrees and choose ports. If a prescribed step is impossible, stop and report failure. These steps take polynomial time in $m$ and $K$ and do not search for linkages. The failure probability is at most $M^{-3}+2\e^{-M}+3/m<4/m$. The procedure does not certify the linkage property.

\parthead{14}{Chromatic number at logarithmic girth}
\begin{corollary}\label{cor:chi}
Let $k\ge\Kmin$ and $n\ge(k-1)^{44}$ be integers. There are a hypohamiltonian graph and a hypotraceable graph of order $n$ with
\[
 \kappa=\delta=k,\qquad \Delta\le k+1,\qquad
 \gr\ge\lfloor\log_{k-1}\sqrt n\rfloor-3,\qquad
 \chi\ge \frac{k}{5\log k} .
\]
Alternatively, with the same degree, connectivity and girth bounds, every integer chromatic number from $3$ to $\lfloor k/(5\log k)\rfloor$ can be prescribed.
\end{corollary}

\lead{Proof.} We use the deletion argument of Erd\H os \cite{Erdos} to choose $F$. Put $N=\lfloor\sqrt n\rfloor-1$, $\beta=\lfloor9k/20\rfloor$ and $g_1=\lfloor\log_{k-1}\sqrt n\rfloor-3$. In the random graph on $N$ vertices with edge probability $\beta/N$ the expected number of cycles shorter than $g_1$ is at most
\[
        \sum_{j=3}^{g_1-1}\frac{\beta^j}{2j}
        \ \le\ \beta^{g_1-1}\ \le\ \frac{\sqrt n}{(k-1)^4}<\frac N{100}.
\]
A degree is stochastically dominated by a binomial variable of mean $\beta$ with $N$ trials. Since $k/2\ge10\beta/9$, the probability of degree at least $k/2$ is at most $\exp(-\beta/171)<1/100$ by the Chernoff bound $\Pr(X\ge(1+t)\beta)\le\exp(-t^2\beta/(2+t))$. Thus with probability greater than $1/2$ the two counts together are at most $N/10$, by Markov's inequality.

Set $s=\lceil 2N\log\beta/\beta\rceil$. The expected number of independent sets of size $s$ is at most
\[
   \left(\frac{\e N}{s}\right)^s
      \exp\left(-\frac{\beta s(s-1)}{2N}\right)\ <\ \e^{-s}\ <\ \half .
\]
Indeed the logarithm divided by $s$ is at most $1-\log(2\log\beta)+\beta/(2N)<-1$. Choose a graph satisfying the count bound with no independent set of size $s$. Delete every vertex of degree at least $k/2$ and one vertex of every cycle shorter than $g_1$. The remaining graph $F$ has $f\ge 9N/10$ vertices, girth at least $g_1$, maximum degree at most $k/2$ and independence number at most $s-1$. Hence
\[
 \chi(F)\ \ge\ \frac{f}{s-1}\ >\ \frac{9\beta}{20\log\beta}
 \ \ge\ \frac{k}{5\log k},
\]
using $\beta\ge4k/9$. Apply Theorem~\ref{th:host} with $K=k$. Since $f+1\le\sqrt n$, we have $n/(f+1)\ge\sqrt n\ge(k-1)^{22}$ and $g\ge g_1$. For any smaller prescribed chromatic number at least three, first remove vertices of $F$ one at a time until it is reached. A removal lowers the chromatic number by at most one, keeps the girth bound and can only increase the ratio $n/(f+1)$. \myend

The factor $\half$ in the logarithm comes from the allocation of vertices. We use about $\sqrt n$ vertices for $F$, and each needs its own intermediate junction. For fixed prescribed girth and chromatic number one can instead fix $F$ and $K$ as $n$ grows, leaving only a bounded number of exceptions to degree $K$.

\parthead{15}{A checkable example of girth eight}\label{sec:example}
\begin{proposition}\label{prop:example}
There is a $4$-connected hypohamiltonian graph of girth eight with $1682$ vertices and $3383$ edges. It has $1644$ vertices of degree four and $38$ of degree five.
\end{proposition}
In this section and Appendix~A we call the five bipartite pieces of a block bags for ease of comparison. We make no assumption that they have the linkage property of Section~2. The verification uses only specific paths in them.

\lead{Construction.} The graph has six \emph{members} in cyclic order, namely a balanced $80$-vertex junction $J$, two copies $D_0,D_1$ of a $400$-vertex block, a positive vertex $x$ joined to a negative vertex $y$, and two further copies $D_2,D_3$ of the block. Consecutive members are joined by the three individual edges of a link of Section~5, without matchings (Figure~6).
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Link & Edges\\
\midrule
$D_0$ to $D_1$ and $D_2$ to $D_3$ & $uw,\ wu,\ vv$\\
$D_0$ to $J$ and $D_3$ to $J$ & $p,r$ to positive vertices and $q$ to a negative vertex\\
$D_2$ to $xy$ & $px,\ rx,\ qy$\\
$D_1$ to $xy$, reversed & $py,\ ry,\ qx$\\
\bottomrule
\end{tabular}
\end{center}
The six attachment vertices in $J$ are distinct.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 sp/.style={circle,fill=ink,inner sep=1.4pt}]
\foreach \n/\x in {0/0,1/2.05,2/6.15,3/8.2}{
 \draw[thick,fill=white] (\x-.42,-.31) rectangle (\x+.42,.31);
 \node at (\x,0) {$D_{\n}$};
}
\node[sp,label={[label distance=-1pt]above:$x$}] (x) at (4.1,.27) {};
\node[sp,label={[label distance=-1pt]below:$y$}] (y) at (4.1,-.27) {};
\draw[line width=.5pt] (x)--(y);
\draw[very thick] (.42,0)--(1.63,0) node[midway,above] {$R$};
\draw[very thick] (6.57,0)--(7.78,0) node[midway,above] {$R$};
\draw[very thick,densely dashed] (2.47,0)--(3.86,0);
\node[above,font=\footnotesize\sffamily] at (3.14,.03) {reversed};
\draw[very thick] (4.34,0)--(5.73,0) node[midway,above] {$L$};
\draw[thick,fill=white] (4.1,-1.5) circle (.46);
\node at (4.1,-1.5) {$J$};
\draw[very thick] (0,-.31)--(0,-1.5)--(3.64,-1.5);
\draw[very thick] (8.2,-.31)--(8.2,-1.5)--(4.56,-1.5);
\node[above] at (1.8,-1.5) {$L$};
\node[above] at (6.4,-1.5) {$L$};
\begin{scope}[xshift=10.6cm,yshift=-.6cm]
\foreach \c/\y in {p/.75,r/0,q/-.75}{
 \node[sp,label={[label distance=-1pt]left:$\c$}] (l\c) at (0,\y) {};
 \node[sp,label={[label distance=-1pt]right:$\c$}] (r\c) at (3.4,\y) {};
}
\node[sp,label={[label distance=-1pt]above:$x$}] (xx) at (1.7,.42) {};
\node[sp,label={[label distance=-1pt]below:$y$}] (yy) at (1.7,-.42) {};
\draw[line width=.5pt] (xx)--(yy);
\draw[line width=.9pt,densely dashed] (lp)--(yy) (lr)--(yy) (lq)--(xx);
\draw[line width=.9pt] (rp)--(xx) (rr)--(xx) (rq)--(yy);
\node[font=\footnotesize\sffamily] at (0,1.3) {in $D_1$};
\node[font=\footnotesize\sffamily] at (3.4,1.3) {in $D_2$};
\end{scope}
\end{tikzpicture}
\figtext{\textbf{Figure 6.} The ring of six members, and the two links at $x,y$ in detail. The vertices $p,r,x$ are positive and $q,y$ negative. The dashed link is the only one joining vertices of opposite signs.}
\end{figure}

The bag model is the incidence graph of the symplectic generalised quadrangle over $\mathbb F_3$. Its points are the one-dimensional subspaces of $\mathbb F_3^4$ and its lines the two-dimensional subspaces that are totally isotropic for the alternating form pairing coordinates $(1,2)$ and $(3,4)$. There are $40$ of each, every point lies on four lines, and the incidence graph has girth eight. The junction $J$ is this whole graph, with the points positive.

For $Q_i$ remove $\sigma_i$ points, noncollinear if two. Then $A_i$ consists of the remaining points and $B_i$ of the $40$ lines. The lines through removed points have spare degree and carry the edges to $q,u,w,v,t,r$ and the two edges of each of the types $23$ and $45$. In $Q_1$ one further incidence is detached and replaced by an edge to $p$ at its point and an edge to $u$ at its line. The second edge from $p$ to $A_1$ and the single edges of the types $pe$, $wd$ and $tb$ end at points that keep their four lines. Over the four blocks these $16$ points, the $16$ vertices $r,u,w,v$ and the six attachment vertices in $J$ are the $38$ vertices of degree five. The block has exactly the edge types of the table of Section~3 except that it has no $A_iA_{i+1}$ edges. It does not realise the general multiplicities. For instance $r$ has four neighbours in $B_4$ and $t$ has three in $B_1$. It has two edges of each of the types $23$ and $45$, so Lemma~\ref{lem:two} holds for it by the remark after that lemma, which needs no $A$-part matchings or other multiplicity bounds. Its ends are $L=\{p,r,q\}$ and $R=\{u,w,v\}$. The exact incidence and attachment lists are in the file \texttt{pieces.json}, and \texttt{example.edges} lists the $3383$ edges. These data files and the programs named below are ancillary files of this draft, in its directory \texttt{checks}.

\lead{No spanning cycle.} Suppose $C$ is a spanning cycle. Each member is balanced and induces a bipartite graph. Record at each end of a link the signed number of its edges in $C$, with the signs taken in the member at that end. The two records at a member sum to zero. The two records of a link agree, except that those of the reversed link are negatives of each other. Going once round the ring therefore changes the sign seven times, and every record vanishes. Each link has a single edge of one of the two signs. Hence $C$ uses either no edge of a link or exactly two, one of each sign. Call the link \emph{used} in the second case.

Every member meets a used link. At a member with one used link, $C$ induces a single path joining the two ends of that link. At a member with two used links it induces two disjoint paths on the four link ends. Either both paths join the two links, and we say that the member \emph{crosses}, or each path returns to its own link. At the member $xy$ with two used links, each contributes one incidence at $x$ and one at $y$. Thus $xy$ itself is absent and the two paths are single vertices, each connecting the links. This member crosses. Cut the ring at each unused link and at each member with two used links that does not cross. If there is any cut, this leaves runs of consecutive used links whose intermediate members cross, each closed at both ends by a path inside one member. The part of $C$ on each run is a nonempty union of cycles, so there is only one run. Consequently at most one link is unused. If all six links are used, at most one member fails to cross. If one link is unused, the four members not at that link all cross.

Two blocks joined by an $R$-link cannot both cross. If they did, both links at each of them would be used, and their common $R$-link would use $vv$ and one of $uw,wu$. The block containing the end $u$ of that edge would have two disjoint spanning paths from $L$ to $R$ with ends $v,u$ in $R$, contrary to Lemma~\ref{lem:two}.

Each of the pairs $\{D_0,D_1\}$ and $\{D_2,D_3\}$ therefore contains a member that does not cross. This excludes the case of six used links. In the remaining case the two members that do not cross are the ends of the unused link, yet no link joins a block of the first pair to a block of the second. Hence $C$ does not exist.

\lead{Verification.} The program \texttt{verify\_example.py} rebuilds the graph from \texttt{pieces.json} and checks the quadrangle coordinates, simplicity, the part sizes, the edge types, the signs and the degree sequence. It computes the girth by breadth-first search from every vertex. It proves $4$-connectivity by integral flows, namely four internally disjoint paths between any two of four fixed hubs and a fan of four paths from every other vertex to the hubs. It repeats the exclusion of the end $u$ by enumerating edge counts, and the ring argument by enumerating used links and crossing members. For each of the $1682$ deletions the program joins stored spanning paths of the members along the links and checks every vertex and every edge of the resulting spanning cycle. The existence proofs in Sections~1--14 and~16 use none of these finite computations. \myend

\parthead{16}{All orders at girth four}
For the traversals of Sections~3--8 it suffices to have the linkage property at the chosen ports. The simplest bags need no large constants.

\begin{lemma}\label{lem:complete}
A complete bipartite graph with classes of sizes $m$ and $m+\sigma$, where $m\ge7$ and $\sigma\in\{0,1,2\}$, is a bag.
\end{lemma}
\lead{Proof.} After at most one deletion both classes $X,Y$ have at least six vertices. Let $j\le3$ disjoint pairs satisfying \eqref{eq:balance} be given, of which $j_X$ lie in $X$ and $j_Y$ in $Y$. Take $X$ as the positive class. Then \eqref{eq:balance} reads $|X|-|Y|=j_X-j_Y$. A path that alternates between the classes and joins a given pair can have $c+1$ vertices in $X$ and $c$ in $Y$ if the pair lies in $X$, the reverse if it lies in $Y$, and $c$ in each class otherwise, for any $c\ge1$. Give the $i$-th pair a number $c_i\ge1$ so that the $c_i$ sum to $|X|-j_X$, which is possible as $|X|\ge6\ge j+j_X$. The paths then need $|X|$ vertices of $X$ and $|X|-j_X+j_Y=|Y|$ vertices of $Y$ in all. Distribute the vertices other than the endpoints arbitrarily. Every alternating sequence is a path, because the graph is complete bipartite. \myend

\begin{theorem}\label{th:all}
Let $k\ge3$ be an integer and put $K=\max\{k,5\}$. There is a graph of order $n$ with $\kappa=\delta=k$ and girth four that is
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item hypohamiltonian, for every integer $n\ge1218K+1373$,
\item hypotraceable, for every integer $n\ge3(k+1)(612K+688)+606K+685$,
\item bipartite and hypotraceable, for every even $n\ge10(3K+2)(204k+103)+1400(2k+1)$.
\end{enumerate}
\end{theorem}
\lead{Proof.} Build the graphs of Sections~6, 7 and~8, without a prescribed subgraph, from blocks with these $k$ and $K$ in which every bag is complete bipartite with parameter $m\ge3K+2$. An $A$-part carries at most $3k+1$ exterior edges, counting the link matching at $A_4$, and a $B$-part at most $2K-2$, attained at $B_3$. No class of a junction has to carry more than $2k+6$, the number at a centre with two loops. Every class has at least $3K+2$ vertices, more than each of these numbers as $k\le K$ and $K\ge5$, so all exterior edges can be given distinct ports. By Lemma~\ref{lem:complete} all bags have the linkage property, and Lemma~\ref{lem:routes} holds since $K\ge5$. Sections~3--8 therefore apply and the three graphs are hypohamiltonian, hypotraceable and bipartite hypotraceable respectively.

Every vertex of a bag has degree at least $3K+2$. The special vertices have degree $K$, except $r$, which has degree $k$. So $\delta=k$. For the connectivity delete fewer than $k$ vertices. Every bag stays connected, as both of its classes keep a vertex. The rest of the connectivity argument of Section~9, on the matchings of size $k$, on the $k$ edges joining the graphs or strings and on the special vertices, then applies without change, with no marks to consider. Hence $\kappa=k$. Every bag contains a $4$-cycle. The exterior graph is a forest, and a triangle using a bag edge would require a vertex outside the bag adjacent to both its classes. This is impossible by the port rule and the list of neighbours of each special vertex. Thus the girth is four.

It remains to count. A connection has $101$ bags and $20$ blocks, and a block adds $14$ to twice the sum of its five parameters. With all parameters equal to $3K+2$, a single loop of one connection has $102$ bags and order $2\cdot102\,(3K+2)+280=612K+688$. Two loops of one connection each have $203$ bags and a centre of surplus one, of order $2\cdot203\,(3K+2)+560+1=1218K+1373$. Raising a parameter by one adds two vertices. This gives every even order from $612K+688$ and every odd order from $1218K+1373$, which proves part~1. In part~2 each of the three graphs has $k$ reserved junctions and $k+1$ connections on one loop, hence order $(k+1)(612K+688)$, and a second loop of one connection in one of them adds $606K+685$. In part~3 each of the five strings has $2k+1$ connections, $2k$ intermediate junctions and two end junctions, hence $204k+103$ bags and $20(2k+1)$ blocks. \myend

For even $n$ the bounds $102k+140$ and $3s_k(102k+140)$ of \cite{J} are smaller than those of parts~1 and~2. Those theorems do not supply the odd orders of parts~1 and~2 or the bipartite graphs of part~3. For $k=4$ the thresholds are $7463$, $59\,935$ and $168\,830$. Ancillary programs check instances of all three parts at their respective thresholds for $3\le k\le6$, including the connectivity, the bipartition in part~3 and a spanning cycle (part~1) or spanning path (parts~2 and~3) after each deletion.

\parthead{17}{Scope of the results}
\lead{Degrees within this template.} A degree count obstructs regularity for any choice of bags and links retaining the following features of the block.

\begin{proposition}\label{prop:degrees}
Let a graph contain disjoint induced bipartite subgraphs $Q_2=(A_2,B_2)$ and $Q_4=(A_4,B_4)$ with $|B_2|-|A_2|=1$ and $|B_4|-|A_4|=2$, and two further vertices $r,v$. Suppose that all but at most two of the edges leaving $Q_2$ at $B_2$ end at $v$, that all but at most two of the edges leaving $Q_4$ at $B_4$ end at $r$ or $v$, and that $r$ and $v$ each have a neighbour outside $B_2\cup B_4$. Let $K\ge3$. If all vertices of $Q_2\cup Q_4\cup\{r,v\}$ have degree $K$ or $K+1$, then at least $K-4$ vertices of $A_2\cup A_4$ have degree $K+1$. In no case do all vertices of $Q_2\cup Q_4\cup\{r,v\}$ have degree $K$.
\end{proposition}
\lead{Proof.} Let $a_i$ be the number of vertices of degree $K+1$ in $A_i$. The edges inside $Q_i$ number at most $K|A_i|+a_i$, counted at $A_i$, and at least $K|B_i|$ minus the number of edges leaving $Q_i$ at $B_i$, counted at $B_i$. So at least $K-a_2$ edges leave $Q_2$ at $B_2$ and at least $2K-a_4$ leave $Q_4$ at $B_4$. Hence $v$ has at least $K-2-a_2$ neighbours in $B_2$. Since $r$ has at most $K$ neighbours in $B_4$, the vertex $v$ has at least $K-2-a_4$ there. With its further neighbour, $v$ has degree at least $2K-3-a_2-a_4$. As this is at most $K+1$ we get $a_2+a_4\ge K-4$. If all degrees equal $K$, then $r$ has at most $K-1$ neighbours in $B_4$ and $v$ has degree at least $(K-2)+(K-1)+1>K$. \myend

The hypotheses are the features of the block behind the inequalities $2\le\pB_2\le2$ and $4\le\pB_4\le4$ in the proof of Lemma~\ref{lem:two}, and they hold in every graph built here and in those of \cite{J}. So within this template no graph is regular, and with degrees $k$ and $k+1$ every block has at least $k-4$ vertices of degree $k+1$. The hypohamiltonian graphs of Theorem~\ref{th:main} with $K=k$ have at least $20$ blocks, hence at least $20(k-4)$ such vertices, against at most $2000k$. The proposition says nothing about constructions without this block.

\lead{What remains open here.} For $3\le k<10^4$ the logarithmic construction uses maximum degree $10001$ and requires order at least $9999^{22}$. The threshold is driven by the loss budget in \eqref{eq:facts} and the degree cap in Section~12. It would be of interest to obtain the same leading coefficient $1/\log(k-1)$ and maximum degree $k+1$ for these smaller values of $k$. The argument gives no regular family, by Proposition~\ref{prop:degrees}, and no cubic graph. So it says nothing about cubic hypohamiltonian graphs of girth eight, which would need at least $50$ vertices \cite[Table~1]{GZ}, or about the question of M\'a\v{c}ajov\'a and \v{S}koviera, recorded in \cite[\S6.1]{Z16}, whether there are infinitely many cubic hypohamiltonian graphs with girth and cyclic connectivity seven. Proposition~\ref{prop:example} shows that the least order of a hypohamiltonian graph of girth eight is at most $1682$, against the lower bound $36$ of \cite{GZ}. We do not know the minimum order for either girth eight or girth twelve.

\lead{What has been checked by machine.} Executable checks, in the directory \texttt{checks}, cover the route table of Lemma~\ref{lem:routes}, the counts behind Lemma~\ref{lem:two}, the sign propagation of Sections~5, 6 and~8, the finite example of Section~\ref{sec:example}, sample numerical inequalities from Sections~9--14, and instances of all three parts of Theorem~\ref{th:all} for $3\le k\le6$. A separate enumeration tests rotations and path closure on small bipartite graphs. The directory \texttt{twelve} checks Appendix~A. The probabilistic argument of Sections~10--13 rests on the written proof.

The Lean file \texttt{Assembly.lean} in the directory \texttt{formal} proves, from Mathlib's definition, that a finite simple graph has no Hamiltonian cycle if its vertices are labelled as in Sections~3, 5 and~6, its edges are only of the types listed there, and its chains form one loop or two loops of any length as in Section~6, with the surpluses given there. The bags may be any bipartite graphs of the right surpluses, so Lemmas~\ref{lem:two} and~\ref{lem:zero} and the sign count of Section~6 are proved in the form in which a spanning cycle uses them. This covers the non-Hamiltonian half of the hypohamiltonian graphs of Theorem~\ref{th:main} and of Theorem~\ref{th:all}, part~1, given that these graphs carry such a labelling, which is read off from the construction and not formalised. It excludes edges between different junctions, so it covers neither the prescribed subgraph of Theorem~\ref{th:host} nor the path constructions of Sections~7 and~8, and it says nothing about existence, deletions, degrees, connectivity or girth. Two earlier Lean files check the integer counting core of Lemma~\ref{lem:two} and the sign equations of Sections~5--8, with the balance equations as hypotheses. Their exact scope is listed with them. The files \texttt{Ring.lean} and \texttt{Example.lean} separately rule out a Hamiltonian cycle for the edge list of Section~15. No part of Lemma~\ref{lem:bag} is formalised, and the paper as a whole is not formally verified.

\clearpage
\parthead{A}{A hypohamiltonian graph of girth twelve}
\newcommand{\cnt}[1]{[#1]}
The following example uses only the finite construction of Section~15. We describe it in full so that the reader can check the result without using Lemma~\ref{lem:bag}.

\begin{theorem}\label{app:th:main}
There is a $4$-connected hypohamiltonian graph $G$ of girth $12$ with $16016$ vertices and $32054$ edges. It has $15972$ vertices of degree four and $44$ of degree five.
\end{theorem}

The graph is made of $22$ copies of the incidence graph of the split Cayley hexagon $\mathrm{H}(3)$, twenty of them with one or two points removed, joined by $138$ further edges. It follows the template of the girth-eight example of Section~15, which rests on the five-part block and the two-path obstruction of Jooken \cite[\S2, Lemma~8]{J}. Two changes are needed. The generalised quadrangle of order three is replaced by $\mathrm{H}(3)$, whose incidence graph has girth $12$. A second copy of the hexagon replaces the single edge $xy$ at the other junction. With that edge, the length-seven path from $p$ to $q$ in an adjacent block would close with $xy$ and two link edges to give a cycle of length ten.

\lead{What is proved and what is computed.} That $G$ has no spanning cycle is proved in Section~A.4, from the edge types of a block and the order in which the parts are joined. That $G-z$ has a spanning cycle for each of the $16016$ vertices $z$, that the girth is $12$ and that the connectivity is $4$ are established by computer. A standalone verifier in Python, with no dependencies, rebuilds $\mathrm{H}(3)$ from coordinates, rebuilds $G$ from a $554$-byte description, rechecks the counting behind Section~A.4, and checks the girth, every one of the $16016$ spanning cycles and a certificate of $4$-connectivity.

\parthead{A.1}{The hexagon}
The points of $\mathrm{H}(3)$ are the $364$ points of the parabolic quadric $X_0X_4+X_1X_5+X_2X_6=X_3^2$ in $\mathrm{PG}(6,3)$. Its lines are the $364$ lines of the quadric whose Grassmann coordinates $p_{ij}$ satisfy
\[
p_{12}=p_{34},\quad p_{56}=p_{03},\quad p_{45}=p_{23},\quad p_{01}=p_{36},\quad p_{02}=-p_{35},\quad p_{46}=-p_{13}.
\]
This is Tits's construction in the form of \cite[\S2]{DVM}. The incidence graph $\Gamma$ is bipartite and $4$-regular on $728$ vertices, with girth $12$ and diameter $6$ \cite[\S2]{DVM}. The verifier recomputes all of this. Two elements at distance six are \emph{opposite}.

We number the points $P_0,\ldots,P_{363}$ in lexicographic order of their coordinate vectors normalised to have first nonzero entry $1$, and the lines $\ell_0,\ldots,\ell_{363}$ in lexicographic order of the increasing lists of the numbers of their points. The data files call $\ell_k$ element $364+k$.

\begin{lemma}\label{app:lem:far}
\textup{(a)} Two distinct lines through a point $P$ have distance at least $10$ in $\Gamma-P$. \textup{(b)} If $x$ and $y$ are distinct points of a line $j$, they have distance at least $10$ in $\Gamma$ with the edge $xj$ deleted.
\end{lemma}
\lead{Proof.} (a) A path of length $d$ between the lines in $\Gamma-P$ closes with $P$ to a cycle of length $d+2\ge12$. (b) Let $Z$ be a path from $x$ to $y$ avoiding the edge $xj$. If $Z$ passes through $j$, its part from $x$ to $j$ closes with the edge $xj$ to a cycle, so it has length at least $11$. Otherwise $Z$, $yj$ and $jx$ form a cycle of length $|Z|+2$. In both cases $|Z|\ge10$. \myend

So a vertex added to $\Gamma-P$ and joined to several lines through $P$ lies on no cycle of length below $12$ inside that bag, and the same holds for a vertex joined to $x$ and $y$ after $xj$ is deleted. These are the only ways in which a vertex outside a bag of the construction has more than one neighbour in it.

\parthead{A.2}{The block}
\lead{Bags.} For $i=1,\ldots,5$ let $X_i$ be a set of $\sigma_i$ points of $\mathrm{H}(3)$, where $(\sigma_1,\ldots,\sigma_5)=(1,1,2,2,1)$, the two points of $X_3$ and of $X_4$ being opposite. Let $Q_i=\Gamma-X_i$, with $A_i$ its points and $B_i$ its lines, so $|A_i|=364-\sigma_i$ and $|B_i|=364$. The four lines through a removed point form its \emph{bus}. They have degree three in $Q_i$. In $Q_1$ choose a line $j$ at distance $5$ from the removed point and two points $x,y$ on $j$, and delete the edge $xj$.

\lead{Special vertices and exterior edges.} Add seven vertices $p,r,q,u,w,v,t$ and the following edges.
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Bag & Bus of each removed point, in order & Further edges\\
\midrule
$Q_1$ & $t,t,t,q$ & $p$ to $x$ and $y$, $u$ to $j$\\
$Q_2$ & $v,v$ and two bridges to $B_3$ & $t$ to one point\\
$Q_3$ & $u,u,u$ and a bridge from $B_2$\quad $w,w,w$ and a bridge from $B_2$ & \\
$Q_4$ & $r,r,r,r$\quad $v,v$ and two bridges to $B_5$ & $w$ to one point\\
$Q_5$ & $q,q$ and two bridges from $B_4$ & $p$ to one point\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Each bus line receives exactly one exterior edge, and a \emph{bridge} joins two bus lines in consecutive bags. The block $D$ has $5\cdot728-7+7=3640$ vertices. As in Section~3, abbreviate $A_1,\ldots,A_5$ by $a,\ldots,e$ and $B_1,\ldots,B_5$ by $1,\ldots,5$ in names of edge types. The edges outside the bags then have the types and numbers
\[
\begin{array}{ccccccccccccccc}
pa&pe&r4&q5&q1&u1&u3&w3&wd&v2&v4&t1&tb&23&45\\\hline
2&1&4&2&1&1&3&3&1&2&2&3&1&2&2
\end{array}
\]
and there are no others (Figure~A.1). Give sign $+$ to $B_1,A_2,B_3,A_4,B_5$ and to $p,r,v$, and sign $-$ to the rest. Every edge of $D$ joins opposite signs, and each sign has $1820$ vertices. Put $L=\{p,r,q\}$ and $R=\{u,w,v\}$. In $L$ only $q$ is negative, and in $R$ only $v$ is positive.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 many/.style={line width=1.15pt},one/.style={line width=.45pt},
 two/.style={line width=.45pt,double,double distance=1.3pt},
 sp/.style={circle,fill=ink,inner sep=1.5pt},
 lab/.style={font=\footnotesize,fill=white,inner sep=1pt}]
\foreach \i/\t/\b in {1/{B_1}/{A_1},2/{A_2}/{B_2},3/{B_3}/{A_3},4/{A_4}/{B_4},5/{B_5}/{A_5}}{
 \pgfmathsetmacro\x{2.3*(\i-1)}
 \draw[thick,fill=white] (\x-.5,-.55) rectangle (\x+.5,.55);
 \draw (\x-.5,0)--(\x+.5,0);
 \node at (\x,.27) {$\t$};
 \node at (\x,-.29) {$\b$};
}
\draw[two] (2.8,-.28)--(4.1,.27);
\draw[two] (7.4,-.28)--(8.7,.27);
\node[sp,label={[label distance=-1pt]above:$t$}] (t) at (1.15,1.2) {};
\node[sp,label={[label distance=-1pt]above:$w$}] (w) at (5.75,1.2) {};
\node[sp,label={[label distance=-1pt]above:$u$}] (u) at (2.3,1.95) {};
\node[sp,label={[label distance=-1pt]above:$q$}] (q) at (4.6,2.7) {};
\node[sp,label={[label distance=-1pt]below:$v$}] (v) at (4.6,-1.2) {};
\node[sp,label={[label distance=-1pt]below:$r$}] (r) at (7.75,-1.2) {};
\node[sp,label={[label distance=-1pt]below:$p$}] (p) at (4.6,-2.05) {};
\draw[many] (t)--(.3,.55) node[lab,pos=.5] {$3$};
\draw[one] (t)--(2.0,.55);
\draw[many] (w)--(4.9,.55) node[lab,pos=.5] {$3$};
\draw[one] (w)--(6.6,.55);
\draw[one] (u) to[out=180,in=82] (-.15,.55);
\draw[many] (u) to[out=0,in=110] node[lab,pos=.45] {$3$} (4.45,.55);
\draw[one] (q) to[out=180,in=95] (-.38,.55);
\draw[many] (q) to[out=0,in=90] node[lab,pos=.5] {$2$} (9.2,.55);
\draw[many] (v)--(2.55,-.55) node[lab,pos=.5] {$2$};
\draw[many] (v)--(6.65,-.55) node[lab,pos=.5] {$2$};
\draw[many] (r)--(7.15,-.55) node[lab,pos=.55,xshift=9pt] {$4$};
\draw[many] (p) to[out=180,in=-90] node[lab,pos=.5] {$2$} (0,-.55);
\draw[one] (p) to[out=0,in=-90] (9.2,-.55);
\end{tikzpicture}
\figtext{\textbf{Figure A.1.} The block $D$. Each rectangle is a bag $Q_i=\Gamma-X_i$, drawn with its positive part on top. Heavy lines carry the indicated numbers of edges, thin lines one edge and double lines the two bridges. Whenever a special vertex has several neighbours in a part $B_i$, they lie on one bus. The edge from $u$ to $B_1$ ends at the detached line $j$. The two edges from $p$ to $A_1$ end at $x$ and $y$.}
\end{figure}

$D$ is the block of Section~15 with the generalised quadrangle replaced by $\mathrm{H}(3)$, and it is a spanning subgraph of Jooken's block $D(m_1,\ldots,m_5)$ with $m_i=364-\sigma_i$ \cite[\S2]{J}, in which $p,r,q,u,w,v,t$ play the roles of $\ell_1^+,\ell_2^+,\ell^-,r_1^-,r_2^-,r^+,t^-$. The next lemma is therefore the first assertion of \cite[Lemma~8]{J}. We give the short argument in the form needed here, since it uses nothing but the table of edge types.

\begin{lemma}\label{app:lem:two}
There are no two disjoint paths spanning $D$, each with one end in $L$ and one in $R$, whose ends are $q,x_L$ in $L$ and $v,u$ in $R$.
\end{lemma}
\lead{Proof.} Suppose $F$ is the union of two such paths. Write $\cnt{\tau}$ for the number of edges of $F$ of type $\tau$, and $\pA_i$, $\pB_i$ for the numbers of edges of $F$ leaving $Q_i$ at $A_i$ and at $B_i$. No path ends in a bag, so every vertex of $Q_i$ has degree two in $F$, and counting the edges of $F$ inside $Q_i$ from both sides gives $2|A_i|-\pA_i=2|B_i|-\pB_i$, that is,
\begin{equation}\label{app:eq:local}
\pB_i=2\sigma_i+\pA_i .
\end{equation}
Following a path towards its end in $R$, we cannot encounter $q$ or $x_L$ after the starting vertex, since those are the ends in $L$. Hence a nonempty vertex set that contains neither $v$ nor $u$ has an edge of $F$ leaving it to a vertex other than $q$ and $x_L$.

Suppose first that the edge of $F$ at $v$ does not go to $B_4$. Then $4\le\pB_4=\cnt{r4}+\cnt{45}\le2+2$, so $r$ has both its edges in $B_4$, $\cnt{45}=2$ and $\pA_4=0$. As $r$ is not an end, $x_L=p$. The set $Q_4\cup Q_5\cup\{r\}$ now has edges of $F$ leaving it only to $p$ and $q$, a contradiction.

So the edge at $v$ goes to $B_4$, and $\cnt{v2}=0$. Then $2\le\pB_2=\cnt{23}\le2$, so $\pA_2=0$ and $t$ has both its edges in $B_1$. If $u$ had no edge to $B_3$, then $4\le\pB_3=\cnt{w3}+\cnt{23}\le2+2$ would put both edges of $w$ into $B_3$, and $Q_2\cup Q_3\cup\{w\}$ would have no edge of $F$ leaving it. Thus the single edge at the end $u$ goes to $B_3$, and $\cnt{u1}=0$. Now $Q_1\cup\{t\}$ has edges of $F$ leaving it only to $p$ and $q$, which forces $x_L\ne p$, so $x_L=r$. Then $\cnt{pa}+\cnt{pe}=2$ and $\cnt{q1}+\cnt{q5}=1$. By \eqref{app:eq:local} at $Q_1$, $2+\cnt{q1}=2+\cnt{pa}$. By \eqref{app:eq:local} at $Q_5$ and $\cnt{45}\le2$, $\cnt{q5}\ge\cnt{pe}$. If $\cnt{q1}=1$ then $\cnt{pa}=1$ and $\cnt{pe}=1>\cnt{q5}=0$. If $\cnt{q1}=0$ then $\cnt{pa}=0$ and $\cnt{pe}=2>\cnt{q5}$. Both are impossible. \myend

\parthead{A.3}{The graph}
Let $J$ and $J'$ be two copies of $\Gamma$, with points positive and lines negative, and $D_0,\ldots,D_3$ four copies of $D$. The six \emph{members} $J,D_0,D_1,J',D_2,D_3$ are arranged in a ring, and consecutive members are joined by three edges, a \emph{link} (Figure~A.2).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \n/\x in {0/0,1/2.05,2/6.15,3/8.2}{
 \draw[thick,fill=white] (\x-.42,-.31) rectangle (\x+.42,.31);
 \node at (\x,0) {$D_{\n}$};
}
\draw[thick,fill=white] (4.1,0) circle (.42);
\node at (4.1,0) {$J'$};
\draw[very thick] (.42,0)--(1.63,0) node[midway,above] {$R$};
\draw[very thick] (6.57,0)--(7.78,0) node[midway,above] {$R$};
\draw[very thick,densely dashed] (2.47,0)--(3.68,0);
\node[above,font=\footnotesize\sffamily] at (3.07,.03) {reversed};
\draw[very thick] (4.52,0)--(5.73,0) node[midway,above] {$L$};
\draw[thick,fill=white] (4.1,-1.5) circle (.42);
\node at (4.1,-1.5) {$J$};
\draw[very thick] (0,-.31)--(0,-1.5)--(3.68,-1.5);
\draw[very thick] (8.2,-.31)--(8.2,-1.5)--(4.52,-1.5);
\node[above] at (1.8,-1.5) {$L$};
\node[above] at (6.4,-1.5) {$L$};
\end{tikzpicture}
\figtext{\textbf{Figure A.2.} The ring of six members. Each link has three edges. The $R$-links join $u,w,v$ of one block to $w,u,v$ of the next, the $L$-links join $p,r,q$ of a block to a junction. The dashed link is the only one joining vertices of opposite signs.}
\end{figure}
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Link & Edges & Ends in the junction\\
\midrule
$D_0$ to $D_1$, $D_2$ to $D_3$ & $uw$, $wu$, $vv$ & \\
$D_0$ to $J$, $D_3$ to $J$ & $p$, $r$ to points, $q$ to a line & $P_{118},P_{346},\ell_{148}$ and $P_{112},P_{235},\ell_{11}$\\
$D_2$ to $J'$ & $p$, $r$ to points, $q$ to a line & $P_{284},P_{328},\ell_{322}$\\
$D_1$ to $J'$, reversed & $p$, $r$ to lines, $q$ to a point & $\ell_{51},\ell_{95},P_{213}$\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The ends are listed in the order $p,r,q$. Every link edge joins vertices of equal signs, except that the reversed link joins opposite signs. The order is $4\cdot3640+2\cdot728=16016$. Each copy of $\Gamma-X_i$ has $1456-4\sigma_i$ edges, so a block has $7252-1+30=7281$ edges, and $G$ has $4\cdot7281+2\cdot1456+18=32054$. In $G$ the vertices $p,q,t$ of each block have degree four and $r,u,w,v$ degree five. The other vertices of degree five are $y$ and the three points with a single exterior edge in each block, and the twelve link ends in $J$ and $J'$. That makes $4\cdot8+12=44$.

The six link ends in $J$ are distinct, and so are those in $J'$. Table~A.1 gives the complete description of $D$.

\begin{figure}[!htb]
\centering
\begingroup\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{}}
\toprule
Removed points & $X_1=\{P_{68}\}$, $X_2=\{P_{291}\}$, $X_3=\{P_{32},P_{98}\}$, $X_4=\{P_{60},P_{189}\}$, $X_5=\{P_{230}\}$\\
Deleted incidence & $x=P_{307}$, $j=\ell_{272}$, and $y=P_{87}$\\
Buses & $t,t,t,q$ at $\ell_{221},\ell_{12},\ell_{220},\ell_{222}$ in $Q_1$\quad $v,v$ at $\ell_{324},\ell_{35}$ in $Q_2$\\
 & $u,u,u$ at $\ell_{118},\ell_{119},\ell_{117}$\quad $w,w,w$ at $\ell_{298},\ell_{299},\ell_{300}$ in $Q_3$\\
 & $r,r,r,r$ at $\ell_{199},\ell_{108},\ell_{200},\ell_{201}$\quad $v,v$ at $\ell_{198},\ell_{56}$ in $Q_4$\quad $q,q$ at $\ell_{14},\ell_{259}$ in $Q_5$\\
Single points & $p$ to $P_{48}$ in $Q_5$, $t$ to $P_{249}$ in $Q_2$, $w$ to $P_{14}$ in $Q_4$\\
Bridges & $\ell_{336}\ell_{116}$ and $\ell_{312}\ell_{32}$ from $Q_2$ to $Q_3$, $\ell_{267}\ell_{262}$ and $\ell_{345}\ell_{256}$ from $Q_4$ to $Q_5$\\
\bottomrule
\end{tabular}
\endgroup
\figtext{\textbf{Table A.1.} The block $D$, as recorded in \texttt{data/graph.json}. Points $P_i$ and lines $\ell_k$ are numbered as in Section~A.1. The vertices of $D$ are numbered $p,r,q,u,w,v,t$, then for each bag its surviving points and its lines in increasing order.}
\end{figure}

\parthead{A.4}{No spanning cycle}
\begin{proposition}\label{app:prop:nonham}
$G$ has no spanning cycle.
\end{proposition}
\lead{Proof.} This is the argument of Section~15, with $J'$ in place of the edge $xy$. Suppose $C$ is a spanning cycle. Every member is balanced and bipartite with the signs above, and every edge leaving a member lies in a link. At each end of a link record the number of edges of $C$ in the link with positive end in that member minus the number with negative end there. Since $C$ has degree two at every vertex and every edge inside a member joins opposite signs, the two records at a member sum to zero. The two records of a link are equal, except at the reversed link, where they are opposite. Going once round the ring changes the sign seven times, so every record is zero. At each end of each link exactly one edge has the less frequent sign. So $C$ uses no edge of a link or exactly two, one of each sign, and in the second case we call the link \emph{used}.

Every member meets a used link. At a member with one used link, $C$ induces a single path joining the two ends of that link. At a member with two used links, it induces two disjoint paths on the four ends. Either each path joins the two links, and the member \emph{crosses}, or each returns to its own link.

Two blocks joined by an $R$-link do not both cross. Otherwise both links at each of them are used. The used edges of the $R$-link are $vv$ and one of $uw$ and $wu$, and at the $L$-link of each block they are the edge at $q$ and one at $p$ or $r$. In the block containing the end $u$ of the used negative edge, $C$ would induce paths contradicting Lemma~\ref{app:lem:two}.

Cut the ring at every unused link and at every member with two used links that does not cross. If there are cuts, the edges of $C$ between two consecutive cuts form a nonempty union of cycles, so there is at most one cut. If there is none, all members cross, which the previous paragraph excludes. Hence there is exactly one cut. If it is a member, all links are used and every other member crosses. If it is a link, the two members at that link each have one used link and the remaining four members cross. Either way the members that do not cross are a single member or two adjacent members joined by a link. But one of $D_0,D_1$ and one of $D_2,D_3$ fail to cross, and no link joins $\{D_0,D_1\}$ to $\{D_2,D_3\}$. \myend

\parthead{A.5}{Spanning cycles after a deletion}
\begin{proposition}\label{app:prop:deleted}
For every vertex $z$ of $G$ the graph $G-z$ has a spanning cycle.
\end{proposition}
\lead{Proof by computation.} We follow Sections~3, 5 and~15. Each row of Table~2 selects edges of $D$ outside the bags. Contracting each bag of the selected edges gives a multigraph in which the two listed ends have degree one, all other surviving special vertices degree two and every bag degree two, four or six. An Euler trail from one end to the other passes each bag one, two or three times, and each passage prescribes a pair of distinct ports. A spanning path of $D$, or of $D-z$, results when each bag, or the bag minus $z$, has disjoint paths joining the prescribed pairs and covering it. These \emph{linkages} were found by a rotation and extension search. This gives five spanning paths of $D$, with ends $pu,pw,ru,rw,qv$ of opposite signs, and for every vertex $z$ of $D$ a spanning path of $D-z$ whose ends lie in $L$ and $R$ and have the sign opposite to $z$. In the junctions there are spanning paths between link ends of opposite signs, and for each deleted $z$ a spanning path of the junction minus $z$ between two link ends of the sign opposite to $z$.

Count signs locally in each member. Each intact member reverses the sign and the damaged member preserves it. The reversed link changes the sign once more, so the five intact members and this link give six reversals around the ring. To check the actual endpoints as well as their signs, start with the stored path in the damaged member. Propagate its two link edges around the ring, using the available paths for opposite signs across each intact member. The final choices agree because every opposite-sign pair across an intact member is available. The verifier carries out this assembly for each of the $16016$ vertices $z$, checking every local path and every joining edge. \myend

The witnesses are local. The four blocks are copies, so one set of block paths serves all of them. There are $29$ selections of exterior edges, $3633$ linkages of a bag minus a vertex and $1465$ spanning paths of a junction or a junction minus a vertex. A path is stored as the sequence of choices it makes among the unvisited admissible neighbours in increasing order, with forced steps omitted. All witnesses take $515$ kB compressed.

\parthead{A.6}{Girth and connectivity}
\begin{proposition}\label{app:prop:girth}
$G$ has girth $12$.
\end{proposition}
\lead{Proof by computation.} Each bag contains $12$-cycles of $\Gamma$. The verifier runs a breadth-first search from every vertex and finds no shorter cycle. \myend

Lemma~\ref{app:lem:far} shows why buses and the deleted incidence cost nothing. A special vertex with several neighbours in one bag has them on one bus or at $x$ and $y$, so with a path in that bag it closes only cycles of length at least $12$. The other exterior edges and the link ends were selected using a fixed random seed. The verifier checks the resulting graph independently of the search.

\begin{lemma}\label{app:lem:fan}
Let $S$ be a set of vertices of a graph $H$ such that for every $Y$ with $|Y|\le3$ all vertices of $S\sm Y$ lie in a single component of $H-Y$. If a vertex $x\notin S$ has four paths to distinct vertices of $S$ that share only $x$, then no such set separates two vertices of $S\cup\{x\}$.
\end{lemma}
\lead{Proof.} Let $Y$ be a set of at most three vertices not containing $x$ or a given $s\in S$. One of the four paths avoids $Y$ and ends at some $s'\in S\sm Y$. Since $s'$ and $s$ are not separated by $Y$, neither are $x$ and $s$. \myend

\begin{proposition}\label{app:prop:kappa}
$G$ is $4$-connected, and its connectivity is $4$.
\end{proposition}
\lead{Proof by computation.} Start with a vertex $h$ of $J$ and its four neighbours. Each neighbour is adjacent to $h$, and each pair of neighbours has four internally disjoint paths between them. Add every other vertex in breadth-first order from $h$, each time exhibiting four paths from the new vertex to distinct vertices already added that share only their first vertex. The verifier finds these paths by augmenting flows and checks them directly. By Lemma~\ref{app:lem:fan} no set of at most three vertices separates two other vertices of $G$. As $\delta(G)=4$, the connectivity is $4$. \myend

\parthead{A.7}{Verification and scope}
The ancillary directory \texttt{twelve} contains \texttt{build.py} and \texttt{linkage.cpp}, which construct $G$ from a fixed seed and search for the linkages, \texttt{data/graph.json} with the block of Table~A.1 and the junction attachments, \texttt{data/witness.json.xz} with the stored paths, and \texttt{verify.py}. The verifier shares no code with the build. It reconstructs $\mathrm{H}(3)$ from the coordinates of Section~A.1, rebuilds $G$, checks the order, size, degrees, signs and edge types, and computes the girth. It compares the stored routes with Table~2, and it enumerates all edge-count profiles excluded in Lemma~\ref{app:lem:two} and all patterns of used links and crossings excluded in Proposition~\ref{app:prop:nonham}. It decodes and checks every stored path, assembles the $16016$ spanning cycles of Proposition~\ref{app:prop:deleted} and checks the certificate of Proposition~\ref{app:prop:kappa}. With the option \texttt{-{}-explicit} it also checks each spanning cycle edge by edge in $G$. The graph description and the decoded path data can be compared after rebuilding. Compression can depend on the software version.

Proposition~\ref{app:prop:nonham} rests on the written proof, which the program only repeats in enumerated form. Propositions~\ref{app:prop:deleted}, \ref{app:prop:girth} and~\ref{app:prop:kappa} rest on the computation. We did not try to reduce the order or to use fewer or smaller junctions. A regular graph is out of reach in this template, since by Proposition~\ref{prop:degrees} a graph containing a block of this shape is never regular.

\begingroup
\renewcommand{\refname}
\endgroup
\end{document}